\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifPDFTeX
\pdftrailerid{}
\input{glyphtounicode}
\fi
\usepackage[margin=25mm,footskip=12mm]{geometry}
\usepackage{amsmath}
\ifdefined\XeTeXrevision
\usepackage{unicode-math}
\else
\usepackage{amssymb}
\fi
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdflinkmargin=0.25pt,
  pdftitle={Setup-Free, NIZK-Free, Cubic-Modulus Tight Quantum-Superposition Signatures with Matching Size Bounds from Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Digital signatures from plain LWE under coherent signing queries}}
\let\plainbibcite\bibcite
\renewcommand{\bibcite}[2]{\plainbibcite{#1}{\strut\ensuremath{#2}}}
\makeatletter
\renewcommand{\@cite@ofmt}[1]{\hbox{\kern0.025em #1\kern0.025em}}
\makeatother

\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\ttfamily\fontencoding{T1}\selectfont #1}}}
\newcommand{\eprint}[1]{\mbox{\href{https://eprint.iacr.org/#1}{IACR ePrint #1}}}
\newcommand{\freesampler}{\textbf{F\kern0.04em ree}}

\title{Setup-Free, NIZK-Free, Cubic-Modulus Tight Quantum-Superposition Signatures with Matching Size Bounds from Plain LWE}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle
\begin{abstract}
A signing call can superpose users and classical messages. For each user, all message amplitudes share one
fresh private tape. In our earlier simulation, the check on an encrypted record read the same secret
bits repeatedly, driving the modulus to quartic size. We limit these reads and obtain
$q=\widetilde\Theta(n^3)$ under single-secret decisional Plain LWE with centered binomial errors. A parity
input forces the same exponent within our evaluation-and-opening architecture.

The scheme is stateless and perfectly correct. It uses no setup, random oracle, NIZK or authentication tree.
Even under adaptive classical disclosure of retained keys, we bound the probability that distinct eligible
outputs cannot be matched to distinct permitted calls. Strong plus-one security and both forms of blind
unforgeability follow directly. The reduction runs the adversary once. Its loss in advantage is $32768/4301<8$
with no final additive error. At $n=64$ the default signature shrinks from 9.80~MB to 766~KB for $2^{18}$
calls, but the verification key grows to 1.10~TB. The eventual construction tests a locally accessible
encoding whose length is a polynomial of very high degree. These sizes do not yield a practical scheme or
establish a concrete security level.
\end{abstract}

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}
One fresh signing tape per user must serve all that user's message amplitudes in a coherent call.
The cost of simulating the call depends on another kind of repetition. In the quartic
construction~\cite{PW27sig4}, recovering even one bit of an encrypted record required a pass over the
hidden key. Each return to a key bit brought the same mask into the integer lift. Its contributions
could add before we took the norm, leading to $q=\widetilde{\Theta}(n^4)$.

We bring the exponent down to three without changing the call or the loss. At $n=64$ and $q=2^{63}$ the
default budget of $2^{18}$ calls (262,144) allows a short encrypted address to replace the record. The
signature drops from 9.80~MB to \textbf{766,104~B}. The verification key grows to \textbf{1.10~TB}, of
which the public matrix blocks for the address table alone occupy more than a terabyte. These are format
sizes, not a proposal for deployment. Catalano, Frasca and Giunta~\cite{cfg} report approximately
\textbf{25~KiB} per signature and \textbf{18~TB} per verification key under a different theorem.

At large dimensions we do the opposite: we lengthen the record so that a private test can check it by reading a
small fraction of its symbols. In this regime the signature and its dominant field each have bit length
between $n^{55-o(1)}$ and $n^{109+o(1)}$ by the coarse bounds of Section~12. The cubic estimate concerns
the modulus. Its proof counts reads on one evaluation path, not bits in the record.

\paragraph{Where the exponent is necessary.}
Even a parity test that reads the relevant bits only once can force dense digits along its path.
Appendices~A to C give $q=\Omega(n^3\sqrt w)$ for $w=\log_2 q$ under five restrictions: bitwise outer
evaluation, independent difference masks, an unreduced integer lift, weighted-ball fallback and a uniform
interval comparison. Only the exponent matches. Appendix~D bounds sizes separately for specified response
and field operations. Neither argument bounds all LWE signatures. Appendix~E shows what a caller can
detect if the simulation records an address or changes the correlations between replies.

The concept DOI \doi{10.5281/zenodo.25906769} identifies the series~\cite{PW27sig}.
Table~\ref{tab:history} compares the original basic profile with the next two defaults, without assuming
equal security. Our work on signatures for multiple users and encryption with multiple challenges~\cite{PW27multi} and our
quantum-CCA2 encryption paper~\cite{PW27qcca2} are separate publications, neither precursors in this
series nor prerequisites.

\begin{table}[htbp]
\centering\small
\caption{Plain LWE signature profiles at $n=64$. Historical sizes are rounded in decimal units. The first row is the basic profile, not the original zero-additive-error variant.}
\label{tab:history}
\begin{tabularx}{\linewidth}{@{}l l r L@{}}
\toprule
Version & Modulus tier & Signature & Security statement \\
\midrule
v1.0.0~\cite{PW27basic} & --- & 4.72 TB & Classical loss 12 plus a statistical term. \\
\addlinespace
v1.1.0~\cite{PW27sig4} & Quartic, $2^{87}$ & 9.80 MB & Coherent matching, adaptive classical disclosure and zero final additive error. \\
\addlinespace
This work & Cubic, $2^{63}$ & 766,104 B & Same security and loss; fewer repeated reads. \\
\bottomrule
\end{tabularx}
\end{table}

The last two rows isolate a factor of $9{,}801{,}159/766{,}104\simeq12.79$ in signature length against a
rise from 87.15~GB to 1.10~TB in verification-key size. The error law $\operatorname{Bin}(2n^2,1/2)-n^2$,
coherent game, affine response, overlapping arrays and weighted sampling are unchanged. So is the signed
reduction: $K=32768/4301<8$ multiplies decision advantage, not work, and the final additive term is zero.
The changes are the private label test, the path bound and an explicit checked fallback. The earlier
near-quadratic signature asymptotics do not extend to local testing.

\subsection*{Comparing security guarantees}
Boneh and Zhandry~\cite{bz} introduced coherent chosen-message signing queries. Here two different
signatures on the same message can count twice: we count distinct valid triples. Alagic, Majenz, Russell
and Song~\cite{amrs} introduced blind unforgeability (BU) and its strong variant (sBU), distinguishing
hidden messages from hidden message-signature pairs. Jha et al.~\cite{jha} study splitting unforgeability
for quantum-secure MACs. Agarwal, Reimann and Song~\cite{ars} derive plus-one unforgeability from BU by
smoothing, with polynomial loss. We need no such conversion. Too many triples and a single excluded
triple each preclude a matching, so Q-sEUF-CMA, BU and sBU inherit the bound directly. Our blind games
fix a dyadic exclusion bias and give no separate access to the exclusion function.

Boyen~\cite{boyen} developed standard-model lattice signatures using input-dependent lattice mixtures and vanishing trapdoors. Micciancio and Peikert~\cite{mp} developed gadget trapdoors and sampling techniques; Ducas and Micciancio~\cite{dm} improved short standard-model lattice signatures. Katsumata and Yamada~\cite{ky} give a precedent for avoiding NIZK in the different setting of group signatures. We make no individual priority claim for eliminating any one of these resources.

Two earlier approaches remove the signing-query count from the loss for short lattice signatures. Boyen and Li~\cite{BL16} reduce signature security to SIS and the security of an instantiated pseudorandom function (PRF). Their LWE result concerns identity-based encryption. Alperin-Sheriff and Apon~\cite{AA17} replace the PRF evaluation by a weak-PRF evaluation and obtain constant loss. Neither comparison identifies classical signing queries with the coherent calls studied here.

\begin{table}[htbp]
\centering\footnotesize
\caption{Comparison by security model. A dash means not compared, not absence of a feature. Sizes are reported signature and verification-key sizes, not estimates at a common security level. RO denotes a random oracle.}
\label{tab:work}
\setlength{\tabcolsep}{2.7pt}
\begin{tabularx}{\linewidth}{@{}P{19mm}P{30mm}L P{20mm}P{19mm}P{19mm}@{}}
\toprule
Work & Assumption, modulus; setup & Signing interface and game & Corruption & Loss & Sig.\ / VK \\
\midrule
CCLM~\cite{cclm} & LWE, superpolynomial $q$; plain & Coherent signing, BU & --- & --- & --- \\
\addlinespace
CCLM~\cite{cclm} & SIS; QROM & Coherent signing, BU & --- & --- & --- \\
\addlinespace
PW~\cite{pw} & Lattice; nonprogrammable RO & Lattice signatures & Adaptive & Tight & --- \\
\addlinespace
HLWG~\cite{hlwg} & LWE; standard model & Classical signing, strong multi-user security & Adaptive & Quadratic in security parameter & --- \\
\addlinespace
CDLTW~\cite{search} & Search LWE; RO & Lattice signatures & --- & Tight & --- \\
\addlinespace
CFG~\cite{cfg} & LWE and PRF; standard model & Stateless signatures; ordinary EUF-CMA & --- & Query dependent & 25 KiB / 18~TB \\
\addlinespace
This work & Plain LWE, $\widetilde\Theta(n^3)$; no setup or RO & Coherent fresh-tape matching; Q-sEUF-CMA, BU, sBU & Adaptive classical & $32768/4301$; one run & 766,104 B / 1.10~TB \\
\bottomrule
\end{tabularx}
\end{table}

Table~\ref{tab:work} separates modulus, oracle access and reduction loss. Chatterjee et al.~\cite{cclm} give a plain-model LWE construction with superpolynomial modulus and an SIS construction in the QROM. Pan and Wagner~\cite{pw} use a nonprogrammable random oracle.

Han et al.~\cite{hlwg} achieve almost-tight strong multi-user security under adaptive corruptions in the
standard model. Their loss is quadratic in the security parameter; neither additional users nor additional
signatures increase it. Chen et al.~\cite{ubisec} also study almost-tight strong security for short lattice
signatures. The tight search-LWE result~\cite{search} uses the random-oracle model.

\paragraph{Modulus versus modulus-to-noise ratio.}
In the notation of Catalano, Frasca and Giunta (CFG)~\cite[Theorem~5 and the discussion on p.~37]{cfg},
$k$ is the LWE dimension, $n$ an encoding length and $\beta$ a noise bound. Their choice gives
$q/\beta=\Theta(\lambda n^2)=\widetilde\Theta(k^3)$, a cubic ratio rather than a cubic bound on $q$ alone.
For ordinary EUF-CMA their bound adds a PRF advantage to $8\vartheta$ times a sum of a scaled LWE advantage
and $2^{-\lambda}$, where $\vartheta$ bounds the number of signing queries. In contrast, (1) bounds coherent
matching failure with a constant coefficient and no additive term. The two size examples therefore do not
compare schemes under a common theorem.

The meta-reductions of Bader et al.~\cite{bjls} distinguish, in particular, unique and efficiently
rerandomizable schemes. An impossibility claim for a randomized signing interface would have to meet
their restrictions. Finite bounds for the Fujisaki--Okamoto transform and one-way-to-hiding~\cite{chenfo},
and linear-depth one-way-to-hiding with single-copy inputs~\cite{chenlinear}, concern other quantum
reductions. The recent preprints enter the comparison only; none is a premise of our proofs.

\section{Matching signatures to coherent calls}

One call may involve many users, yet it can account for at most one output. The failure event in (1)
occurs when no assignment to actual calls covers all the eligible outputs.\par\nopagebreak

\noindent\textbf{Main theorem.} Let $n\ge64$, $h=\lceil\log_2 n\rceil$. Set $H=h\lceil\log_2 h\rceil$ by
default, or $H=h^2$. With $1\le N\le2^H$ users and a call budget $0\le Q\le2^H$, every quantum adversary in
the following experiment gives one decision algorithm $\mathcal D$ satisfying
\[
 \boxed{\epsilon_{\rm match}\le \frac{32768}{4301}\,
 \operatorname{Adv}_{\rm DLWE}(\mathcal D),\qquad
 q=\widetilde{\Theta}(n^3).} \tag{1}
\]

There is no additive term. The reduction runs the adversary once, forward, with overhead polynomial in
$n,N,Q$ and the cost of processing the adversary's inputs and outputs. It neither rewinds nor estimates a
sign, guesses a target or measures the adversary's private registers. Section~10 gives the sample count.
Neither honest algorithm takes $N,Q$ as inputs. Each profile eventually accommodates every polynomial
schedule, although the budget caps themselves can be superpolynomial in $n$. The reduction need only be
polynomial in the actual budget parameters.

Key generation is per user. Signing is stateless, randomized and correct on every honest tape. There is no
setup, CRS, NIZK, random oracle, QROM or extra computational assumption. The local test below is part of a
public matrix evaluation. Only the security simulation ever constructs a record or its polynomial tables. An
honest signer sends uniform field data. Verification uses public matrix equations and range checks. We claim
the modulus improvement and a sub-MB signature at $n=64$ for the default profile. The asymptotic field length
in this construction can be a very large polynomial.

\subsection{Assumption and gap convention}

Write $\mathcal R=\mathbb Z/q\mathbb Z$. One ordinary decision instance consists of independent uniform
columns $v\in\mathcal R^n$ and associated scalars. In the LWE law the scalars are $s_\star^Tv+e$ for one
common independent uniform $s_\star\in\mathcal R^n$, with independent errors
\[
 \chi=\operatorname{Bin}(2n^2,1/2)-n^2,\qquad
 E=n^2,\qquad |e|\le E,\qquad \operatorname{Var}(e)=n^2/2.
\]
In the uniform law all the scalars are independently uniform. The input is classical and the test can be
quantum. Columns are \textbf{unconditioned}, including the possibility of zero. For any test $D_j$, $g_j$ is
its signed output-one probability under LWE minus that under uniform. Advantage is the absolute gap. The
computational hypothesis is quantum hardness of this distribution for polynomially many samples. Equation (1)
is a reduction and uses no assertion about concrete bit security or conversion from a different error
distribution.

\subsection{Coherent signing and adaptive disclosure}

The adversary receives all $N$ independent verification keys. At any point between calls it may adaptively
name a user by a classical index and obtain that user's complete retained key, even on repeated requests.
Signing continues after disclosure. The retained key contains neither erased key generation coins nor
tapes of earlier calls.

At invocation $c$ the signer draws fresh private coins independently for each user $u$. With these coins
fixed, let $\sigma_{cu}(m)$ denote the signature on an $n$-bit message. The gate acts by linear extension of
\[
 |u,m,z\rangle\longmapsto |u,m,z\oplus\sigma_{cu}(m)\rangle . \tag{2}
\]
The target is arbitrary, and the system may be entangled with a reference. Coherent user selection counts
as one call. Within it, every message amplitude for a given user sees the same tape. The channel averages
conjugation by the resulting gates. A second invocation draws new coins even if the caller intends to undo
the XOR. Invalid indices give a fixed answer. The caller cannot choose the coins, recover a previous tape,
access a purification of the channel or request coherent disclosure.

We also allow an efficient classical control chosen before each call, evaluated reversibly on
$(u,m,\sigma_{cu}(m))$ and classical history. Where disallowed, use a fixed failure answer, e.g. zero XOR.
This includes singleton classical requests, message exclusions and allowing everything. Section 11 treats an
optional independent hidden exclusion set.

The eligible outputs are the distinct verifying triples $(u,m,\sigma)$ for never-disclosed users, in order
of first occurrence in the final classical list. A matching assigns each such triple a \textbf{different actual
invocation} $c$ satisfying all three conditions:

\begin{itemize}
\item $\sigma=\sigma_{cu}(m)$ in full,
\item the answer at $(u,m)$ is allowed on that call,
\item the pre-gate input has positive weight on $(u,m)$.
\end{itemize}

Weight is the trace of the input block just before the gate, at the realized classical history and with
the private classical tapes fixed. Equivalently it is the squared norm of the corresponding projection of
a purification. The experiment does not measure the query. We write $\epsilon_{\rm match}$, or $\epsilon$,
for the probability that no such injection exists. The weight condition enters only the definition;
the reduction never tests it.

In particular, with $q_s$ actual calls, $q_s+1$ distinct verifying triples at eligible users imply failure.
This is randomized \textbf{strong Boneh--Zhandry plus-one} security, here called Q-sEUF-CMA. Different
signatures on one message count separately. Restricting to distinct user-message pairs gives the ordinary
counting guarantee. For classical requests one fresh triple already violates matching. Any output on an
always excluded or always unsupported input also violates it. We make no identification of negligible
positive weight with zero.

\subsection{Why the modulus changes}

Two reads of different hidden bits bring independent masks into the lift. Two reads of the same bit bring
back the same mask, so we must add its signed digit matrices before using independence across bits.
On a path with $r_j$ reads of bit $j$, the resulting upper bound for the lift is proportional to
\[
                    a\sqrt{g\sum_j r_j^2/k}.
\]
Thus $\sum_j r_j^2$ need only be quasi-linear in $n$. Decrypting a long field in the quartic
construction~\cite{PW27sig4} required quasi-linearly many reads of each bit of a common hidden LWE key.
For sufficiently large $n$ our private test inspects only polylogarithmically many encrypted symbols.
It need not recover the record. On arbitrary submitted data, either a separate deterministic decoder
recovers a full valid opening or the private test rejects with probability at least $3/4$. We invoke this
alternative while the private test coins are still independent of the selected output.

There are two different reasons to bound a lift. A disclosed key reveals the outer secret and its masks,
so the outer bound must hold simultaneously for all inputs. We charge exceptional keys in the proof and
provide a fallback that preserves perfect correctness even on those keys. For the inner test we can first
select an output by its public table image and the list of labels, before consulting hidden checks. A bound
on one such path suffices in addition to the prepared paths.

The order of the argument reflects this distinction. With an old label we count the exact responses one
gate can explain, allowing interference between its input components. With a fresh label we pair two
choices of the outer secret up to disclosure and then test the selected output against the inner program.
Every statistical comparison of signing calls couples the complete controlled maps.

\section{Parameters and estimates}

The width of a residue determines the cost of a read, while the number of reads determines how large a
modulus the comparison needs. We resolve this dependence by testing candidate widths in increasing order.

Let $l(x)=\lceil\log_2 x\rceil$, $r(x)=\lceil\sqrt x\rceil$ for positive arguments. For each candidate
integer $w\ge3h$, put
\[
\begin{gathered}
 q=2^w,\quad g=nw,\quad a=10g,\quad D=11g,\quad k=\lfloor g/(4l(a))\rfloor,\\
 I=l(H+1),\quad o=g+1,\quad p=w-l(2E+1),\quad \Delta=2^{w-p},\\
 c=\lfloor h/2\rfloor+15,\quad C=2^c,\quad P=2^{l(2aC)},\\
 l_H=\lceil g/c\rceil,\quad l_m=\lceil n/c\rceil,\quad b_X=1+l_H+l_m,\quad Y=P+(b_X-1)(C-1).
\end{gathered}\tag{3}
\]
The digit width $c$ is local to response parameters and is unrelated to an invocation index. The number of
inner hidden bits is $i$, the read bound is $T\ge\sum_j r_j^2$, the public array matrix has width $a_W$, and
the field has $m_\pi$ rows. The following rule is deterministic for each candidate.

\begin{itemize}
\item \textbf{Address mode}, $H\le3h$. A single digit must hold the address, so we skip candidates until
$p\ge H$. The table contributes two bits per slot, giving $i=1+I+3g+2^{H+1}$,
$T=4g$, $m_\pi=1$, $a_W=0$.
\item \textbf{Array modes}, $H>3h$. Both alternatives have $a_W=4g$. The direct scan gives
\[
\begin{gathered}
 b_\pi=H+2g(4H-4),\qquad M_D=4b_\pi,\\
 i_D=1+I+3g+2w,\qquad T_D=i_D M_D^2.
\end{gathered}
\]
For local access, the counts depend on the grid side $b_0$, its dimension $m$ and the size $f$ of the
auxiliary field:
\[
\begin{gathered}
 b_0=l(g),\qquad m=\min\{j\ge1:b_0^j\ge g^6\},\\
 D_0=m(b_0-1),\qquad D_1=2D_0+b_0-1,\\
 s_f=\text{least power of two at least }l(64(m+1)(D_1+1)),\qquad f=2^{s_f},\\
 R=256f^4,\qquad M_A=s_f\big(R f^2+2m(D_1+1)+2\big),\\
 i_A=1+I+2g+15m s_f,\qquad T_A=gM_A^2+i_A,\\
 Z=f^m\left(1+(D_1+1)\sum_{j=0}^{2m-1} f^j\right).
\end{gathered}
\]
When $T_D\le T_A$, the direct scan gives $(i,T,m_\pi)=(i_D,T_D,\lceil b_\pi/p\rceil)$. Otherwise the triple is $(i_A,T_A,\lceil s_f
Z/p\rceil)$. The unused alternative creates no key or signature fields. The first bit in every mode is a
bypass bit used only by one simulation.
\end{itemize}

The read bound fixes the lift radius, which in turn enters the bound on relations:
\[
\begin{gathered}
 L=r((34a)^2gT/k),\quad s=5r(l(256D)),\quad B=2s r(D),\\
 U=\max\{2BL+1,\ r(a)Y,\ 4n,\ 4r(g)\},\\
 \delta=2^{-g},\qquad \eta=\delta^{3/2},\qquad \lambda=63/64,\qquad \beta=1/128.
\end{gathered}\tag{4}
\]
We choose the least admissible $w$ satisfying $q\ge4096nU$. The same $T$ covers the outer read-once path of length $o$.

Vectors are columns. Unless specified otherwise, norms are Euclidean or the induced operator norms.
Modular equations are over $\mathcal R$ and residual magnitudes $|\cdot|_q$ use representatives in
$[-q/2,q/2)$. Lifts and responses use ordinary integer arithmetic. Write $G=I_n\otimes(1,2,\ldots,2^{w-1})$. Brackets $[z]$ give ordinary little-endian
digits in coordinate order, also applied columnwise, so $G[z]=z$. These differ from the signed digits below.
An unsigned residue takes $w$ bits. Other integer intervals encode the offset from the minimum in as many
bits as the ceiling logarithm of the cardinality. Serialization follows column order for matrices and the
specified tuple and index orders, bits and digits low first. Unused codes, wrong lengths, failed checks,
trailing bits and failure symbols all cause rejection.
Coins are independent unless otherwise specified. All algorithms use bounded fair-bit tapes.

\subsection{Finite bounds}

We have $18\le H\le h^2\le n$ by checking $h=6,7$ and doubling thereafter. Hence $g\ge1152$, $18H\le g$,
$l(a)\le g/64$, $g/(8l(a))\le k\le g/56$ and $p\ge h-2>0$. Also $C\le g^2$ by $g\ge3h\,2^{h-1}$, $2aC\le
P<4aC$ and $P<Y<2P$ by $l_H+l_m\le2g$. In particular
\[
 \sqrt a\,Y\le U,\qquad 2\sqrt{ag}\sqrt g\le L,\qquad
 \sqrt{(2BL)^2+1}\le U . \tag{5}
\]
The middle inequality uses $T\ge g$, $k\le g$, $a=10g$. The system always has $i\le g^4$. For the address
case use $2^H\le (2n)^3$. In the array cases $m\le2b_0$, $D_1+1\le 5b_0^2$, $s_f\le5b_0$ by the definitions
and $b_0\ge11$ (use $2(11+3l(b_0))\le5b_0$). Thus $15m s_f\le150 b_0^2<g^2$.

A convenient crude bound for the actual choice is $T\le 4g(32gH)^2$ in all cases, by comparison with the
direct scan. Thus $L<g^6$, $B<g^2$, $U<g^9$ by substitution using $g\ge1152$. In particular $4BL^2+2<2^g$ and
$2(2LB+3)<(Ls)^2$. For the latter use $L\ge34a\sqrt g$ and $B=2s r(11g)$. We use the common error budget
\[
                 1000g^6 (N+1)^2(Q+1)^2\delta^2\le\eta. \tag{6}
\]
Indeed $10+6l(g)+4(H+1)<g/2$. The elementary log bounds here follow by checking the first interval at $1152$
and then the left endpoints after powers of two.

At $w=64h$, $g\le64n^{3/2}$ and $4096n g^9\le2^{66}n^{29/2}<n^{64}$, so the search terminates. Uniformly for
$3h\le w\le64h$, $b_0=\Theta(\log n)$, $m=O(\log n/\log\log n)$, $s_f=O(\log\log n)$ and
$f=\operatorname{polylog}(n)$. Thus $f^{3m}=n^{O(1)}$ and all counts are polynomial. In particular
$T\le\widetilde O(n)$ since $T_A$ has this order and address mode uses only $4g$. Eventually $H>3h$ and
$T_A<T_D$. This gives
\[
 L=\widetilde O(n^{3/2}),\qquad B=\widetilde O(n^{1/2}),\qquad
 Y=\widetilde O(n^{3/2}),\qquad U=\widetilde O(n^2).
\]
In $Y$ it matters that $C=\Theta(\sqrt n)$ with a fixed multiplier. To make the polylogarithmic factor
explicit, $D_1=O(h^2/\log h)$ and $f\le 4[64(m+1)(D_1+1)]^2=O(h^6/(\log h)^4)$. Thus $M_A=O(h^{36})$ and
$T=O(gh^{72})$ uniformly throughout the search interval. Substitution gives $L=O(g^{3/2}h^{36}\sqrt h)$,
$B=O(\sqrt{gh})$ and $4096nU=O(n^3 h^{39})$. A candidate $3h+39l(h)+O(1)$ therefore succeeds eventually.
Conversely $T\ge g$ and $k\le g/(4l(a))$ imply $BL=\Omega(g^2 h)$, so this rule also requires $q=\Omega(n^3
h^3)$. These bounds apply across jumps in the rounded parameters.

\subsection{Binary images}

For uniform $A$ of height $n$ and width $d$, distinct binary columns have a unit in their difference, so
their images collide with probability $2^{-g}$. For a binary source independent of $A$ with collision
probability $\gamma$, the expected total variation distance of its image from uniform given $A$ is at most
$\tfrac12\sqrt{2^g\gamma}$. The image has average collision probability $\gamma+(1-\gamma)2^{-g}$. Its excess
over $2^{-g}$ controls the squared deviations; Cauchy--Schwarz followed by concavity of the square root
gives the distance bound. For fair bits and $d\ge10g$ the
bound is at most $\delta^4$. A fixed translation is harmless. For a difference of two independent columns one
may fix the second one. For independent columns telescope given the matrix, then average. When translating by
auxiliary data the binary source must remain fresh conditional on those data and the matrix.

\subsection{Testing a selected relation}

The two decision laws give exactly the same public matrices. To exploit this fact, the test builds the
matrices from disjoint challenge columns and withholds every response until it has selected at most one
nonzero integer vector $z$ giving a vanishing matrix product with $\|z\|\le U$, padded by zeros as needed.
Without a selection it returns zero. Otherwise it tests whether the centered response inner product has magnitude at most
$8nU$. Under LWE the secret term cancels and the independent error sum has variance at most $n^2U^2/2$. The
second moment bound gives failure at most $1/128$. Under uniform the sum is uniform on multiples of
$\gcd(q,z_1,z_2,\ldots)$ by equal fibers of this homomorphism. The gcd is at most $U$, so acceptance is at
most $(16nU+U)/q\le1/128$. The selection has identical law at the two endpoints. The signed gap is at least
$\lambda$ times its probability. This use of relations is internal to the decision reduction.

\section{Evaluation with bounded operator norm}

The evaluator publishes a matrix at each node but propagates a private lift through only one child.
To bound that lift, we first need a deterministic choice of signed digits whose norm is small even when
the two child matrices are arbitrary.

\subsection{A deterministic digit map}

In \S\S3--4 only, $P,C,Y$ denote local matrices, distinct from the scalars in (3). For every $n$ by $g$
matrix $Y$ we construct a $g$ by $g$ integer matrix $K=\mathsf{Dig}(Y)$ with
\[
             GK=Y,\qquad K_{uv}\in\{-1,0,1\},\qquad \|K\|\le2\sqrt g . \tag{7}
\]
For a single residue with ordinary bits $b_j$ start with carry $c_{-1}=0$. If $b_j+c_{j-1}$ is even use digit
zero and half the sum as carry. Otherwise choose a fair carry in $\{0,1\}$ and digit $b_j+c_{j-1}-2c_j$.
Discard the final carry. This telescopes modulo $q$. Each digit has conditional mean zero, so a random column
$x$ has $\mathbb E xx^T\preceq I$. This random procedure is only used to define expectations for the
deterministic algorithm.

We derandomize one column at a time. Starting at $S=0,b=2g$, we maintain
$\operatorname{tr}(bI-S)^{-1}\le1/2$ and $S\prec bI$. Before each new column let $B_0=((b+2)I-S)^{-1}$ and
$d=\operatorname{tr}(bI-S)^{-1}-\operatorname{tr} B_0$. By eigenvalues $d\ge2\operatorname{tr} B_0^2>0$.
Hence
\[
 \mathbb E\,x^T(B_0+B_0^2/d)x\le \operatorname{tr} B_0+1/2\le1.
\]
At each carry the algorithm minimizes the conditional expectation on the left, breaking ties toward zero.
For any prefix the future cross terms have mean zero, and a two-state carry scan gives the expected squared
digits. All comparisons use rational arithmetic. A nonzero chosen column has $x^T B_0 x<1$ and
$x^T B_0^2 x/(1-x^T B_0x)\le d$. Multiplication verifies the inverse update $B_0+B_0xx^TB_0/(1-x^TB_0x)$, so
adding $xx^T$ to $S$ and 2 to $b$ preserves the invariant, also for zero. At the end $KK^T\prec4gI$. All
inverses are of polynomial dimension with polynomial bit length by the determinant bound. The entries of $S$
are sums of at most $g$ signed units. The two-state scans use dyadic probabilities with at most $g$ random
choices per column.

\subsection{Programs}

For an $n$ by $a$ base $A$, encode bit $\xi_j$ by
$V_j=A R_j+\xi_j G$. All masks are independent differences of two independent fair binary $a$ by $g$
matrices. In a deterministic acyclic binary branching program use terminal $(C,P)=(fG,0)$ and at the node
reading bit $j$ use
\[
 K'=\mathsf{Dig}(C_1-C_0),\qquad C=C_0+V_j K',\qquad P=P_{\xi_j}+R_jK'. \tag{8}
\]
Only the first two operations are public. Substitution gives $C=A P+f(\xi)G$. Following the single child
whose lift enters (8) gives a root lift $\sum_j R_j F_j$, where $F_j$ sums the digit matrices for all reads
of $j$ on this path. Hence $\|F_j\|\le2\sqrt g$ times the number of these reads. For the outer program each
bit occurs only once per path. The inner program may return to the same bit many times.

The scan order is public and part of the scheme: equivalent Boolean programs need not yield the same matrix.
Unless otherwise specified, indices increase, coordinates occur in order and bits run low first. In $\mathsf{Dig}$
the scan visits columns in order, then residues and their carry decisions in that same order. For fixed
public inputs we unroll the log-space scans by time and configuration, merging identical configurations at
equal time and shortcutting public transitions. The zero child precedes the one child and both precede the parent.
Predicate scans stop on the first failure. A read means a node querying one indexed
hidden bit. The index is computed in the current configuration. No scan of intervening hidden positions is
needed. Since $w=O(\log n)$, a constant number of residues, polynomially bounded counters and indices take
logarithmic space. Polynomially many configurations and time steps suffice. Public evaluation works even on
matrices originally drawn uniformly.

\subsection{Conditional bound for one path and simultaneous outer bound}

The digit matrices depend on the public images of the masks. Conditioning on those images fixes the matrices
but changes the law of the mask entries. We bound just the moments needed under this conditional law.

Suppose the base is uniform. Except on a set of bases of probability at most $\delta^2$, the following holds
for every fixed collection of the individual binary column images and fixed hidden bits. For one program
input chosen independently of the remaining mask randomness conditional on this data, take its hidden path.
If bit $j$ is read $r_j$ times there, with $\sum_j r_j^2\le T$, then
\[
                 \Pr[\|P\|>L\mid\text{base, images, bits, input}]\le\delta^4. \tag{9}
\]
The public digit matrices have already been fixed, even if they depend on all images. A choice using
additional independent data or sampling the outcome distribution of a circuit using only the images is
permitted.

For every deletion of at most $2k$ positions from the base, the expected distance of the remaining binary
image from uniform is at most $\tfrac12 2^{(g-a+2k)/2}$. Markov's inequality for each deletion, summed
over the possible deletions, bounds the exceptional probability by
\[
         a^{2k+1}2^{3g/2}\tfrac12 2^{(g-a+2k)/2}\le\delta^2 ,
\]
where the exceptional event is that some distance exceeds $\delta^{3/2}$. The inequality uses
$2k\log_2 a\le g/2$ and \S2. Outside this event every point mass has relative error at most $\delta^{1/2}$.
For a fair column $X$, conditioning on its image changes probabilities on up to $2k$ positions by a
multiplicative factor in $1\pm3\delta^{1/2}$: the factor is the ratio of the translated deleted-column
probability to the full one.

Fix a unit vector $u$ in dimension $a$ and let $X'$ be an independent copy with the conditional law of $X$. The
variable $Y'=u^T(X-X')$ is symmetric. For $1\le j\le k$, the change of its $2j$-th moment from unconditional
independent bits is at most $8\delta^{1/2}a^j$. Expand by row indices and use the restricted probabilities,
bounded products of differences and $\|u\|_1\le\sqrt a$. The unconditional moment is at most $(2j)!/(4^j
j!)$, by comparing coefficients of $\prod_t\cosh(u_t z/2)^2$ to $\exp(z^2/4)$ using $(2j)!\ge2^j j!$. Since
$k\log_2 a\le g/4$, the change is at most one. Dividing by $(2j)!$, the resulting coefficient is at most
$2/j!\le (2a/k)^j/j!$. For $j>k$, use $|Y'|\le\sqrt a$ and $(2j)!/j!\ge j^j$, giving $(a/k)^j/j!$. Thus
$\mathbb E e^{zY'}\le\exp(2az^2/k)$. Jensen gives the same bound for $u^T(X-\mathbb E X)$. A centered
difference of two columns with their own fixed images has bound $\exp(4az^2/k)$.

Given all individual images the constituent columns remain independent. For unit $u,v$ put $C_F=2\sqrt{gT}$.
Then $\sum_j\|F_jv\|^2\le C_F^2$ by (7) and the path bound. Multiplying the moment estimates and optimizing
exponential Markov gives
\[
 \Pr[|u^T(P-\mathbb E P)v|\ge t]\le2\exp(-t^2k/(16aC_F^2)).
\]
Each mask mean entry has magnitude at most $8\delta^{1/2}$. By Cauchy--Schwarz the mean operator norm is at
most $8\delta^{1/2}\sqrt{ag\max(i,o)}\, C_F\le a C_F/\sqrt{k}$ using \S2.

To pass from a bilinear form to the operator norm, we evaluate the tail bound at $t=8a C_F/\sqrt k$ on
$1/4$-nets of the two unit spheres. Maximal separated sets suffice, of sizes at most
$9^a,9^g$ by disjoint balls of radius $1/8$. Approximating both vectors costs at most half the centered
operator norm. Since $2\cdot9^{a+g} e^{-4a}\le\delta^4$ and $2t+a C_F/\sqrt k\le L$, (9) follows.

For any one user's outer program there are at most $2^{g+2w}$ inputs $(v,b,y)$. Its bits are independent of
the base and masks before publication. The probability of \textbf{any} unbounded outer lift, on true or false
inputs, is at most
\[
              \omega=\delta^2+2^{g+2w}\delta^4\le2\delta^2 .
\]
This union is only for the proof. It includes inputs depending on the secret masks, for example after disclosure. For
the inner program we will use (9) on a short selected list in free sampling order, without taking a union
over the field.

\section{Sampling and reversing syndromes}

The signer samples an opening before it knows the resulting syndrome. The decision test sometimes receives
the syndrome first. In either order the output must meet the range and equation checks even if every sampling
trial fails.

For $x=(x_L,x_R)$ of block lengths $a,g$ write
\[
 |x|_*^2=\|x_L\|^2/L^2+\|x_R\|^2,\qquad \mathcal B=\{x\in\mathbb Z^D: |x|_*\le B\}.
\]
The reference free distribution on this set has mass proportional to $\exp(-|x|_*^2/s^2)$. The reference
opening at $y$ under $J$ is its conditional distribution on $Jx=y$. The two bounded algorithms below are
called \freesampler{} and \textbf{Open}. Each is within $\delta^6$ of its reference law, and always gives the
required membership and equation when a stated lift is available. The samplers use no secret beyond the
specified lift. The two scales in this norm are important. If $J=[A\mid AP]$ and $\|P\|\le L$, then on
\textbf{every} accepted string
\[
              Jx=A(x_L+Px_R),\qquad \|x_L+Px_R\|\le2BL. \tag{10}
\]

\subsection{Bases and a finite sampler}

For $J=[A\mid AP+G]$ with $\|P\|\le L$ the lift stacks $-P,I_g$. Its product with $[y]$ serves both as
initial point and as fallback since it has $|\cdot|_*\le\sqrt{2g}$. Let $S$ be block diagonal with columns $2e_j-e_{j+1}$,
ending each block with $2e_w$. For Gram--Schmidt process the \textbf{second block first} in the following
basis of the integer kernel modulo $q$, with $[-A]$ denoting the digits of the modular negation.
\[
 \begin{pmatrix} I&-P\\0&I\end{pmatrix}
 \begin{pmatrix} I&0\\{[-A]}&S\end{pmatrix}. \tag{11}
\]
The columns vanish under $J$ and the determinant magnitude is $q^n$, the index by gadget surjectivity. In the
weighted coordinates the first processed block maps $z$ to $(-PSz/L,Sz)$. Its singular values lie in
$[1,3\sqrt2]$ since $S$ is twice the identity minus a shift of norm one. For the other block, after removing
that span, a linear combination with coefficients $z$ is the projection of $(z/L,0)$ perpendicular to the
graph $\{(-Pu/L,u)\}$. Its norm is between $\|z\|/(\sqrt2 L)$ and $\|z\|/L$ by the triangle inequality and
Cauchy--Schwarz. This bounds the successive orthogonalized lengths too, by minimizing over earlier columns.

For \freesampler{} use the identity basis and zero initial point. In both cases each weighted Gram--Schmidt
length $\ell_j$ lies in $[1/(2L^2),5]$.

Normalizing separately at each displacement could bias the successful points. Instead we reserve the same
denominator for every shift on a given axis and charge the unused mass to failure.

\begin{itemize}
\item A trial starts at the initial point and visits basis columns in reverse Gram--Schmidt order. Given the
later choices, the current projected displacement on axis $j$, upon adding integer multiple $z$ of column
$j$, is $\ell_j(z+c_j)$ for a known rational $c_j$. Earlier columns cannot change it. Define
$h_j=s\sqrt\pi/\ell_j$ and fix a rational dyadic upper denominator $d_j$ in
$[(1+1/(32D))h_j,(1+1/(16D))h_j]$, independently of the shift. Give $z$ mass
\[
               \exp(-\ell_j^2(z+c_j)^2/s^2)/d_j
\]
and fail the trial with the remaining mass. Discard choices with displacement magnitude exceeding $B$ and
fail on final weighted norm exceeding $B$.
\item The one-axis sum of the \textbf{numerators} for any shift differs from $h_j$ by relative error at most
$1/(128D)$. Indeed periodizing $e^{-t^2/u^2}$ gives Fourier coefficients $u\sqrt\pi e^{-\pi^2 u^2 r^2}$ for
integer $r$. Integrate the translates over one period to obtain the integral on the line. Differentiating the
Fourier integral and integrating by parts gives $F'(\xi)=-2\pi^2 u^2\xi F(\xi)$, with $F(0)=u\sqrt\pi$ by the
two-dimensional polar integral. The series converges absolutely and equals the continuous periodic sum, since
the Ces\`aro means convolve with $(\sin(\pi m x)/\sin(\pi x))^2/m$, of integral one and vanishing mass off any
neighborhood of zero. The nonconstant terms relative to the constant are bounded by
$2e^{-\pi^2u^2}/(1-e^{-\pi^2u^2})$ with $u=s/\ell_j\ge r(l(256D))$. The bound also holds at width $\sqrt2s$.
\item Each lattice point has exactly one coefficient list. Before finite precision, its mass in a successful
trial equals its reference weight divided by $\prod_j d_j$. This uses the \textbf{same denominators at every
shift}, so all normalization biases cancel. Summing without truncation gives total weight at least
$(1-1/(128D))^D\prod h_j$ by successive summation. The weight outside the ball is at most
\[
 e^{-B^2/(2s^2)}(\sqrt2)^D (1+1/(128D))^D\prod h_j ,
\]
by comparing with the wider Gaussian. Thus success exceeds $1/2$ and the untruncated relative tail is below
$\delta^8$ since $D=11g$. Explicitly the wider-law bound divided by the lower total is at most
$2e^{-2D}2^{D/2}<\delta^8$. The remaining total divided by $\prod d_j$ is at least
$(1-\delta^8)(1-1/128)(1-1/16)>1/2$, by Bernoulli and $(1+1/(16D))^{-D}\ge1-1/16$. The per-axis cutoff
removes no point inside the ball.
\item The finite sampler rounds each surviving \textbf{mass} down to a dyadic multiple of
$2^{-22g}$ with absolute deficit at most $2^{-20g}$. It draws $22g$ fair bits and assigns unused counts to trial
failure. For example, one can compute a certified lower endpoint with enclosing width at most $2^{-22g}$ before
flooring, clipping below at zero. Enumerate the integers in the indicated displacement interval using squared
rational comparisons. There are at most $4BL^2+2<2^g$ by (3)--(5). The denominators may be chosen by taking
the midpoint multiplier between the two displayed factors, approximating that product by dyadic interval
bisection to width $1/(256D)$ and using the lower endpoint. For $\pi$ one may use
$16\arctan(1/5)-4\arctan(1/239)$ (tangent addition) with alternating-series bounds. For $e^{-x}$ use rational
Taylor bounds with remainder $x^{j+1}/(j+1)!$, stopping when the required interval is obtained. Here $0\le
x\le B^2/s^2$. The factorial bound gives polynomially many terms. Gram--Schmidt uses rational squared lengths
and dot products. The determinant bound on minors gives polynomial bit lengths, and the successive integer
choices grow by at most a polynomial-bit multiplicative factor per step. Hence these are bounded polynomial
computations.
\item The sampler returns the first success among $12g$ trials, or the stated fallback if all fail. Coupling to the exact
trials gives distance at most $12gD\,2^{-19g}+2^{-12g}\le\delta^6$. Fallback also respects every verification
condition.
\end{itemize}

\subsection{Changing the order of sampling}

Let $A$ be a uniform $n$ by $a$ matrix. For any $J=[A\mid C']$ the expected distance of $Jr$, given $J$, from
uniform for an independent reference free $r$ is at most $\delta^3$. The bound can be taken to be a function
of $A$ alone, valid for all $C'$ simultaneously.

Removing the ball truncation costs $\delta^8$ and restores a product law. Fix the last coordinates and the consecutive pairs
$\{2z,2z+1\}$ of the first $a$ product-Gaussian coordinates. Except on pair cells of total probability at
most $\delta^8$, each pair contains a value of magnitude at most $LB$, since a bad cell forces the vector
outside the ball. In every good pair the ratio of the two masses is bounded by
$\exp((2LB+3)/(Ls)^2)\le2$. The remaining independent bits have collision probability at most $(5/9)^a$. All
other contributions to the syndrome are translations, which disappear from the \textbf{distance} for each
fixed pair cell and prefix. Average these cell distances as a function of $A$. By \S2 its expectation on good
cells is bounded by $\tfrac12\sqrt{2^g(5/9)^a}$, and $(5/9)^{10}<2^{-8}$. Adding both exceptional terms gives
the claim.

For a fixed matrix the distance between the two reference orders
\[
 (r,\ v=u+Jr)\quad\text{and}\quad
 (r\text{ conditioned on }Jr=v-u,\ v\text{ uniform})
\]
equals the syndrome distance, by factoring the same conditional law within each fiber. Extend empty fibers by
failure. If a bounded lift with gadget term $G$ is available, using \freesampler{} in the first order and
\textbf{Open} in the second adds at most $2\delta^6$. In particular, changing all $NQ$ preparations costs at
most $3NQ\delta^3$, including matrix and mask data. This follows by telescoping conditionally on the
precomputed matrices and other header inputs, with independent samples per position, then averaging. One may
stop with zero credit on bad lifts before the comparison. The bound on the remaining mass still averages over
the original base law, since the indicator of a good lift is at most one. There is no conditioning on a
successful run.

\section{Private label tests}

In local mode the test has a smaller task than the decoder. It must accept every prepared record and
frequently reject a string on which decoding fails, but it need not reconstruct an opening. This lets it
probe a few symbols instead of scanning the whole record. For a short enough address we can even dispense
with openings.

A label $t$ is an $n$-residue vector with $g$ ordinary bits. Only the reduction makes a list of $2^d$ labels
for $2\le d\le H$. An inner program reads its bypass bit first. A one returns one immediately. Otherwise it reads
the $I$ bits of $d$ once and rejects outside this interval. Real inner matrices are uniform and have no
assigned bits. In the programmed comparisons the same $d$ is used throughout each list.

\subsection{Array and binding equation for the two array modes}

Both array modes bind the label at an address through the same public matrix $W$ of height $n$ and width $4g$.
For $2\le d\le H$ let $z\in\{0,1\}^d$ be an address with positions numbered from one. Write
\[
\begin{gathered}
 S_0=\{1,\ldots,d\},\qquad S_d=\varnothing,\qquad T_j=S_{j-1}\mathbin{\backslash} S_j,\\
 S_j=\{1,\ldots,d-j-1\}\cup\{d-j+1\}\quad(0<j<d).
\end{gathered}
\]
Let $c_j=2^{|T_j|}$ and $W_j$ be the first $c_jg$ columns of $W$. Both endpoint widths are 2 and all interior
widths are 4. Thus $\sum_j c_j=4d-4$, including $d=2$. Read restricted bits in increasing position order, low
bit first.

A record contains the address and $d$ vectors $u_j$ of $c_j$ blocks, each block of $g$ ternary integers. Put
$L_j(z)u_j=G$ times block number $\mathrm{int}(z|T_j)$ starting at zero. With a common digest $C_*\in\mathcal
R^n$, the full equations are
\[
 L_1(z)u_1=t,\qquad L_j(z)u_j=W_{j-1}u_{j-1}\quad(2\le j\le d),
 \qquad W_du_d=C_* . \tag{12}
\]
For different labels with the same address, dimension and digest, the vectors must differ. At the last
differing index the next equation or final digest gives a nonzero relation on $W_j$ of norm at most $4\sqrt
g$. Zero-pad to $W$.

\textbf{Simultaneous filling.} Start with an arbitrary table $f_0(z)=t_z$. At step $j$ the old table is on
$S_{j-1}$. For each assignment $r'$ to $S_j$ and $\alpha$ to $T_j$ read the old value $v_{r',\alpha}$ at the
induced assignment on $S_{j-1}$. This is well defined by containment in the disjoint union. With assignments
ordered as binary integers form suffix sums in residues
\[
 D_{r',\alpha}=\sum_{b\ge r'}v_{b,\alpha},
 \qquad (u_j(r'))_\alpha=[D_{r',\alpha}]-[D_{r'+1,\alpha}]
\]
using zero for the empty suffix and subtracting digits over the integers. The new table is $f_j(r')=W_j u_j(r')$. At
$r'=z|S_j$ the selected block maps under $G$ to the previous value. The last table has only one row, giving
$C_*=f_d(0)$. The vectors at those restrictions prove (12). This takes $O(2^d\operatorname{poly}(n,H))$
operations. Consecutive interior partitions overlap, for instance at $d=5$ the first three index sets are
$1235,124,13$. Suffix sums run across whole rows of assignments. There is no key tree, Merkle computation or
path of sibling digests. Neither signer nor verifier constructs any list.

\subsection{Encrypted data in the comparisons}

A field $\tau=(M_t,y_t)$ has $m_\pi$ rows and $n+1$ columns in total, with the last column $y_t$. Concatenate
the indicated record bits with zero padding to $m_\pi p$ bits and partition in order into $p$-bit unsigned
digits $c_\pi$. For $\theta\in\mathcal R^n$ round each unsigned residue $a'$ of $y_t-M_t\theta$ to
$\lfloor(a'+\Delta/2)/\Delta\rfloor\bmod 2^p$ and concatenate the results. A comparison field
\[
 M_t\text{ uniform},\qquad y_t=M_t\theta+\Delta c_\pi+e_t,\qquad
 e_t\gets\chi^{m_\pi} \tag{13}
\]
recovers every digit even through wrap, since $\Delta>2E$. On every submitted field this specifies a string,
whether issued or otherwise. To recover a chosen bit, one pass over the $g$ bits of $\theta$ with public
positional weights suffices. Real signing draws both components uniformly.

\textbf{Address mode.} Only the chronological address needs encoding, in $d$ bits. The hidden bits after the prefix
are $\theta$, two independent uniform $g$-bit vectors and two bits per entry of a table of capacity $2^H$. At
each occupied address store the two binary inner products of the vectors with the label bits. Fill unused
entries by zero. The program decrypts the single digit by one scan, rejects nonzero padding, and compares the
two products on the input label with the two bits at that address. The address fits in logarithmic space in
this mode. There are at most $1+I+3g+2\le4g$ single reads on a path, independently of table capacity. Every
issued field passes. Given any fresh label and submitted field independent of the vectors, the address is
fixed given $\theta$. The label differs from the entry's label at that address. Thus the pass probability is
at most $1/4$, using two independent fair inner products on a nonzero binary difference. No array or full
opening is needed here.

\textbf{Direct array mode.} The $d$ address bits precede the vectors of \S5.1 in order, with two bits per
ternary entry, offset one and code 3 invalid. The test checks zero padding. The hidden bits following the prefix are
$\theta$ and two pairs $(\alpha_j,h_j)$ of a uniform independent $n$-residue vector and its scalar product
with the prepared digest $C_*$. The program checks (12) after applying each $\alpha_j^T$ to both sides, using $h_j$ for
the last right side. Every issuance passes. A syntax error is rejected. A nonzero residual has a uniform
scalar product on a subgroup of size at least two. Hence on an invalid full record independent of these
vectors the rejection probability is at least $3/4$.

Here the cost of decryption recurs: every field bit can require a pass through $\theta$, using public row
and positional weights. The direct test first scans the entire decoded field for syntax. For each fingerprint
and equation it recovers at most two address bits to select the left block, then scans its $g$ entries with
the corresponding scalar weights of $\alpha_j$. For each $W_j$ product it reads each entry once and recomputes
its column coefficient by scanning the relevant vector $\alpha$ once. One more scan gives the label product.
Only counters and a constant number of residues are live. The number of reads of each bit of $\theta$ is at
most
\[
 m_\pi p+2\big(2H+2Hg+2g(4H-4)\big)\le M_D
\]
by $m_\pi p<b_\pi+p$ and $H\ge18$. Each other hidden bit is read at most $1+Hg+g(4H-4)\le M_D$ times. Thus
\S3 applies even if the full address does not fit in logarithmic workspace.

\subsection{Local array mode, a correction lemma}

Local access replaces the syntax scan by a test on lines. Even if the submitted table is arbitrary, we
need a deterministic candidate for the whole assignment. Here and in \S\S5.4--5.5, $m$ denotes the grid
dimension in \S2. The field $\mathbb F$ has $f=2^{s_f}$ elements in the binary tower of \S11, ordered by
unsigned representation. All polynomial degrees in \S\S5.3--5.5 refer to this auxiliary field.
Its use requires no assumption. Write $D'=D_0$. We have $f-1>D'+1$.

For a table $a':\mathbb F^m\to\mathbb F$, test a uniform independent base and direction $x,v$ by asking whether
\[
                        t'\mapsto a'(x+t'v)
\]
is the evaluation of a univariate polynomial of degree at most $D'$. Include zero directions. Let $\nu$ be
the failure probability. For \textbf{any} table define $A'(x)$ to be the plurality over all $v$ of the
extrapolation at zero from the first $D'+1$ distinct nonzero indices on this line. Resolve ties by field
order. All this can be computed by enumeration in time polynomial in $f^m$ and $f$.

\textbf{Lemma.} If $\nu\le1/(32 f^4)$, the relative distance from $a'$ to $A'$ is at most $2\nu$ and $A'$ is
represented by a polynomial of degree at most $D'$ in each variable.

Two independent extrapolations to the same point will agree if they extend to a common polynomial off that
point. For fixed $x$ consider the pullback on $\mathbb F^2$ by $(y,z)\mapsto x+yu+zv$ with $u,v$ independent
uniform. On each affine line missing the origin the base and direction in the two coordinates are independent
as vectors, so the image base and direction are independent uniform by a rank-two linear map, even allowing
degeneracies of the whole pullback. There are at most $2f^2$ lines. With probability at least $1-2f^2\nu$ the
test holds on all lines missing the origin. Then on the punctured plane the table agrees with a polynomial of
individual degrees at most $D'$. Indeed interpolate on a product of $D'+1$ nonzero coordinates in each
direction. Extend along every first-coordinate line at the chosen second coordinates, then along every
second-coordinate line at nonzero first coordinates, and finally extend to the remaining points on the
punctured axes. This uses uniqueness on $D'+1$ points each time. In particular the two extrapolations at $x$
along $u,v$ agree. For their common probability vector $(p_j)$ this gives $\max p_j\ge\sum
p_j^2\ge1-2f^2\nu$. Thus for every $x$ a uniform direction gives $A'(x)$ with this probability. Whenever
$a'(x)\ne A'(x)$, that many directions must fail the original line test. Averaging gives distance at most
$2\nu$.

Pointwise agreement alone does not bound the degree along a prescribed line. For an arbitrary line
$x+t'v$ we pull back by $(t',y,z)\mapsto x+t'v+yu+zu'$ with $u,u'$ independent uniform. Lines parallel to
the central line keep their direction, so we recover their degree bound from transverse lines.
On each affine line whose projected base and direction in $(y,z)$ are linearly independent,
the image base and direction are independent uniform. There are fewer than $2f^4$ affine lines in three
dimensions, by counting one-dimensional direction spaces and their cosets. Except on probability $2f^4\nu$
all these tested lines are good.

On that good event fix any $z\ne0$. All lines in $(t',y)$ with directions $(a_1,1)$ are good. With
$(0,1),(1,1)$ as axes, interpolation on a product grid gives the whole plane as a bivariate polynomial
of individual degrees at most $D'$ in those axes, hence of total degree at most $2D'$ in the original
coordinates. Its homogeneous part of any degree $j>D'$ evaluates to zero at every $(a_1,1)$ by looking at the
lines through $(0,0)$ in this plane. This uses $2D'<f$, so evaluation on the line preserves polynomial
identity. A polynomial of degree $j<f$ vanishing at all $f$ arguments is zero. Hence the total degree on this
plane is at most $D'$. In particular $t'\mapsto a'(x+t'v+zu')$ has degree at most $D'$ for every $z\ne0$.

Extrapolate from the first $D'+1$ such $z$ to zero. This fixed linear combination is a polynomial in $t'$ of
degree at most $D'$. At each of the $f$ target points the extrapolation uses a uniform $u'$ and equals the
plurality except on probability at most $2f^2\nu$. The total exceptional probability $2f^4\nu+2f^3\nu$ is
below one. A choice exists giving $A'$ everywhere on the target line. This proves the degree bound on every
line. In particular the axis bounds give the claimed representation by tensor interpolation. Here and below
interpolation uses the products of $(X-a)/(b-a)$ over all grid values $a\ne b$ to select $b$. Polynomial
uniqueness and the root bound follow by dividing out linear factors. This proves the lemma.

\subsection{Encoding an actual array check}

Let $\mathcal G$ be the first $b_0$ field elements and $\mathcal X=\mathcal G^m$. Each grid point has a
Lagrange selector $L_j(x)$, the product of the one-variable selectors for its coordinates. It is one at $j$
and zero at other grid points. Our Boolean circuit tests the syntax of a $d$-address and ternary vectors
and all of (12) on $W,t,C_*$. Only the address and vectors are witness bits. We put one variable per wire in
$\mathcal X$ and index the constraints separately in the same grid, both in increasing order with the first
coordinate least significant.

Because each wire occupies a grid point, the circuit order is public. The gates are binary XOR, AND and
unary NOT, with constants. Each digest bit has an input wire fixed by a separate equation, so the wiring
does not depend on its value. The AND of the two code bits detects an invalid ternary entry. The indicators
for codes 0 and 2 select negative and positive contributions respectively; code 1 contributes zero.
For each output coordinate the circuit adds the signed public constants modulo $2^w$ in entry order.
For $G$ products, equality to the one- or two-bit block index also gates each contribution. Bitwise equality
compares the result with the preceding product, the label or the digest as appropriate. All tests must pass.

Ripple addition has carry $(a'\land b')\oplus((a'\oplus b')\land c')$ for operand bits $a',b'$ and incoming
carry $c'$. Each full adder first XORs the two operand bits, XORs that wire with the incoming carry to form
the sum, then reuses the first XOR wire in the carry computation, discarding the final carry out of the word.
Constants, including negations, enter directly. Address, vector and digest inputs receive numbers in
serialization order, followed by syntax and sign indicators in entry order. Products in (12) follow equation,
coordinate and side (left first), then entry and increasing bit. Each gate follows its operands in formula
order, without simplification of public constants. Bit comparisons follow in equation order, then a
left-to-right conjunction of syntax and equality tests. Boolean constraints appear in wire order, defining
equations in output-wire order, and the final acceptance constraint last. Counters and re-enumeration
recover predecessor indices. The two types of products together use at most $8Hng$ entry
contributions of at most $100w$ gates each including selection and addition. Even $10^4 H g^2$ wires cover
this, syntax, inputs and comparisons. Impose $z^2-z=0$ on each wire, and impose each gate equation using
addition for XOR, $1+z$ for NOT and multiplication for AND. Fix each constant and require final output one.
Both counts are at most $3\cdot10^4 H g^2<g^6$. Unused constraints are zero. A satisfying assignment yields a
valid opening by reading the witness wires, and a valid opening supplies a satisfying assignment.

Write the constraints in their indexed order as sums of terms $\lambda_e z_{j_e}^{a_e} z_{k_e}^{b_e}$ with
$a_e,b_e\in\{0,1\}$, repeating an index for a square. Absent factors use the first grid index. Let
$d_e$ be the constraint index of the term. The coefficient for each fixed digest bit occurs in just one
constant term. For an honest assignment extend the wire values, zero on unused indices, to their tensor
interpolant $A'$ on $\mathbb F^m$. Its total degree is at most $D_0$. For any proposed polynomial $A'$ of
individual degrees at most $D_0$, and $z\in\mathbb F^m$, use the expression
\[
 P_z(x,y)=\sum_e L_{d_e}(z)\lambda_e L_{j_e}(x)L_{k_e}(y)
                  A'(x)^{a_e} A'(y)^{b_e}.
\]
The individual degrees in $x,y$ are at most $D_1$. The sum on $(x,y)\in\mathcal X^2$ is the tensor
interpolation in $z$ of the constraint residual vector. If a constraint fails this is a nonzero polynomial of
total degree at most $D_0$ because its grid includes that residual. A nonzero polynomial of total degree $d'$
on uniform independent field arguments vanishes with probability at most $d'/f$. Indeed, for last-variable
degree $j$, the leading coefficient vanishes with probability at most $(d'-j)/f$ by induction, then at most
$j$ roots remain when it is nonzero.

\subsection{Table format, checks and decoding}

The record consists of $Z$ field elements of $s_f$ bits each, in two consecutive tables.

\begin{enumerate}
\item Store the full evaluation table $a'$ of the interpolated wire assignment on $\mathbb F^m$.
\item For every $z\in\mathbb F^m$ and every prefix $(r_1,\ldots,r_j)\in\mathbb F^j$, $0\le j<2m$, store the
$D_1+1$ coefficients, low degree first, of the univariate polynomial obtained from $P_z$ by fixing those
first $j$ arguments, leaving the next free and summing the remaining arguments over $\mathcal G$. The
arguments run through $x$ then $y$. Entries are ordered by $z$, prefix length, then prefix, with the same coordinate
convention as above. These tables depend on the opened record and input, with \textbf{no dependence on
private test randomness}. They can be constructed by finite sums and interpolation in polynomial time because
$f^{O(m)}$ is polynomial.
\end{enumerate}

The hidden bits after bypass and dimension are $\theta$, the $g$ bits of $C_*$ and $15m s_f$ independent fair
bits for a seed. The test reads the seed once and retains it in workspace. Of the seed elements, $12m$
specify an independent uniform affine map from $\mathbb F^5$ to $\mathbb F^{2m}$ (including its translation).
The test evaluates the map at the first $R$ distinct inputs, possible since $f\ge256$. The base-direction
pairs are pairwise independent uniform: any input difference has a nonzero coordinate on which to solve.
The map uses row order with translation last; inputs follow ordinary field tuple order. The other $3m$ elements
give independent $z$ and $r_1,\ldots,r_{2m}$.

\begin{itemize}
\item Run the line test of \S5.3 at every pair. A line can be checked by interpolating from its first $D_0+1$
entries at each remaining point, rereading the entries, using at most $f^2$ probes per line. Reject on
failure.
\item Start a running claimed sum at zero. At stage $j+1$ read the polynomial indexed by $z$ and the
length-$j$ prefix. Check that its sum over $\mathcal G$ equals the running claim. Replace the claim by its
value at $r_{j+1}$. After $2m$ stages check equality to $P_z(r_1,\ldots,r_{2m})$ evaluated using \textbf{two}
table probes at the corresponding $x,y$ in place of $A'(x),A'(y)$. Reject on any failed check, accept
otherwise. Ignore unused bits of this internal decoded record in local mode. This does not apply to the byte
encoding of a signature.
\end{itemize}

The private scan takes logarithmic space. Indeed $m s_f=O(\log g)$, the seed and indices fit, and
interpolation products can be evaluated serially. The two evaluations of a stage polynomial use one
coefficient stream by accumulating its powers at the chosen point and the sums of powers on the grid. At the
final check enumerate the circuit terms and compute Lagrange factors with counters. Public data can be
rescanned. Read a hidden digest bit only for its single constant term. The field arithmetic is polynomial
time. It can also use precomputed public operation tables on this polylogarithmic field. In particular each
hidden bit other than those of $\theta$ is read at most once. Each probed field element needs at most $s_f$
scans of $\theta$, proving the bound $T_A$. Storing a whole line in logarithmic space is unnecessary.

\textbf{Soundness for arbitrary decoded strings.} The second table matters to the test but not to full
decoding. From the first table alone the decoder computes the plurality function of \S5.3, reads its grid
values and checks all wire constraints. It returns the resulting address and opening only if every constraint
holds. This procedure is deterministic and polynomial. On issued strings all checks pass for every seed, by
interpolation and the partial-sum identities. For an arbitrary fixed string where full decoding fails,
consider the following exhaustive cases.

\begin{itemize}
\item If $\nu>1/(32 f^4)$, the number of failed lines has mean $R\nu>8$ and variance at most that mean by
pairwise independence. The second moment bound gives probability less than $1/8$ of zero failures.
\item Otherwise use the lemma's $A'$. Its grid violates a constraint. Except on probability $D_0/f$ in $z$,
the true sum is nonzero. Starting from a false claim, each polynomial that passes the sum check must differ
from the correct partial-sum polynomial while the claim remains false. At that prefix its coefficients depend
only on $z$ and the earlier random values. The probability of changing to a true claim at the next
independent value is at most $D_1/f$. If this never happens then final equality fails unless one of the two
probes differs from $A'$. Unconditionally those two points are uniform, so that exception costs at most
$4\nu$. A union bound gives acceptance at most $(D_0+2m D_1)/f+4\nu<1/4$. This bound ignores the line tests
and never conditions on their success.
\end{itemize}

Thus the rejection probability is at least $3/4$ in either case. A field entry can be completely adversarial,
including one encoding a non-Boolean wire polynomial. The statement is applied before inner programming,
where the hidden seed is independent of the submitted string.

\section{Signing a classical message}

Only the reduction fills the tables of Section~5. In an honest call the signer draws a uniform field,
prepares a header independently of the message and binds the message through an affine response.
We distinguish the public response table $V$ from the public matrices $V^o_j,V^i_j$ of the two
programs. All public matrix draws have $n$ rows. For the outer program the base is $A$, for the inner it is
$A_i$.

\subsection{Key generation}

\begin{enumerate}
\item Draw uniform independent $A,\bar u_o,W,A_i,u_i$ of widths $a,1,a_W,a,1$. Draw $i$ independent uniform
$n$ by $g$ matrices $V^i_j$. The real key has no inner secret. Evaluate the inner program publicly by (8) on
its inputs to obtain $C_i(t,\tau)$ and $J_i=[A_i\mid C_i]$.
\item Draw a uniform $s_o\in\mathcal R^n$ and fair $j\in\{0,1\}$. Encode their $o$ bits in this order under
$A$ with the difference masks of \S3. For public vector $v$ and scalars $b,y$, use the outer program
\[
          f_o(v,b,y)=[\,|y-s_o^Tv-jb|_q\le E\,]. \tag{14}
\]
Scan $s_o$ once by increasing coordinate, low bit first, accumulating the dot product modulo $q$; read $j$ last. Write $C_o,P_o$ for the public
matrix and private lift, and $J_o=[A\mid C_o]$.
\item Compute $P_o$ at the fixed backup input $(u_i,0,s_o^T u_i)$. If the norm exceeds $L$, set $u_o=0$.
Otherwise set $u_o=\bar u_o$. This norm test is independent of $\bar u_o$. Norm comparisons are exact by
positive semidefiniteness of $L^2 I-P_o^T P_o$, for instance rational symmetric elimination with a zero
diagonal requiring a zero row.
\item Publish $(A,u_o,(V^o_l)_l,W,A_i,u_i,(V^i_l)_l)$. Retain $(s_o,j,(R^o_l)_l)$ with the verification key
an external argument. Discard all other coins. On inconsistent stored material, including failed ternary mask
equations or a large backup lift with $u_o\ne0$, signing returns failure.
\end{enumerate}

There is no message guard. The selector and every opening used for the header are available before the
signer touches the input register.

\subsection{Hash and response}

For each fixed-length input, right-pad to a multiple of $g$ bits. Start in state $0^g$ and for each block
$b'$ replace the state $z$ by $[A_{:,1:2g}(z\Vert b')]$, where the submatrix is the first $2g$ columns. Call
the final state $\mathcal H$. Distinct equal-length inputs with equal final states yield a relation on $A$ by
subtracting at the last differing concatenated input. The two outputs there agree by the next step or by
final equality. This nonzero relation has norm at most $\sqrt{2g}$. Only equal-length comparisons are used.

The signer draws $X$ of size $a$ by $b_X$ with independent columns, the intercept $X_0$ uniform in $\{0,\ldots,P-1\}^a$
and the others fair binary. Its public image is $V=AX$ and its label $t$ is the residue vector whose ordinary digits equal $\mathcal
H(\mathrm{enc}(V))$. For a header $B_0$ and message $m$ define
\[
 e(B_0,m)=(1,\mathrm{dig}_C(\mathcal H(\mathrm{enc}(B_0))),
                      \mathrm{dig}_C(m))^T,\qquad \gamma=Xe(B_0,m). \tag{15}
\]
The digest and message occupy $l_H,l_m$ base-$C$ digits respectively with zero high padding. The message map is injective. Arithmetic
for $\gamma$ is integer and every coordinate belongs to $[0,Y)$. An answer in range satisfying $A\gamma=V e$
and differing from the exact answer gives a relation of norm at most $\sqrt a\,Y\le U$ on $A$.

\subsection{Signing}

\begin{enumerate}
\item Draw $X$ and compute $V,t$. Draw a uniform field $\tau$, and independently draw $r_0\gets\mathsf{Free}$
in $\mathcal B$. Compute $J_i$ and $v=u_i+J_i r_0$.
\item Draw uniform $b\in\mathcal R$ and $e\gets\chi$. With $y=s_o^Tv+jb+e$, compute $J_o,P_o$ by (8), (14). If
$\|P_o\|>L$, replace $(r_0,b,y)$ by $(0,0,s_o^Tu_i)$ and recompute $v=u_i,J_o,P_o$. In either case, if the
current norm is at most $L$, use \textbf{Open} with $P_o$ to sample $x\in\mathcal B$ with $J_o x=u_o$.
Otherwise take $x=0$.
\item Put $B_0=(V,\tau,r_0,b,y,x)$. Return $\sigma=(B_0,\gamma)$ from (15). Erase the per-call tapes.
\end{enumerate}

\subsection{Verification and correctness}

On byte strings, \textsf{Verify} first checks the exact byte length and the unused high bits of the last byte, before interpreting any field. For the default $n=64$ signature, the three high bits of byte 766,104 must be \texttt{000}. A nonzero padding bit causes rejection, not normalization. Section~12 gives the full packing rule.
The verifier checks canonical encoding, $r_0,x\in\mathcal B$ and $\gamma\in[0,Y)^a$ over the integers. It recomputes
$t,J_i,v,J_o,e(B_0,m)$ publicly and requires
\[
                     J_o x=u_o,\qquad A\gamma=V e(B_0,m). \tag{16}
\]
No private predicate or knowledge of $X$ is required. For every honest tape (14) is true, so $C_o=AP_o+G$
also on the backup with zero residual. For a bounded lift \S4 guarantees the equation and range even on
sampler exhaustion. If the backup lift itself is too large, key generation made $u_o=0$, and $x=0$ satisfies
the equation and range. Zero $r_0$ is in the ball. The backup does not change $V,t,\tau$ or $X$. The response
equation follows from $V=AX$. This proves perfect correctness.

\subsection{Implementing and coupling calls}

The separation between header and response lets us prepare steps 1--2 and the header independently for
every user before touching the query. A reversible classical circuit selects by user, evaluates (15) and any
control, XORs the answer, then undoes the computation. It can store intermediate Boolean results in clean bits,
copy the output by XOR and reverse the computation. The workspace ends clean. This implements (2) even with phase targets and arbitrary
references. The simulator may retain all classical preparatory data including those for inputs with zero
weight. It retains no value derived from the input registers.

All potential gates can be specified by these classical data. Coupling two such laws costs their total
variation distance by placing the pointwise minimum on the diagonal. On agreement the gates coincide on
\textbf{all} inputs. Equal conditional states at a common history allow identical measurement outcomes and
conditional post-measurement states. Induction handles adaptive controls and disclosures. Thus the classical
distance bounds an event change, and twice that distance bounds a payoff change for payoffs in $[-1,1]$. If a
comparison uses a stopped history, equality is needed only through that stop.

\section{Old labels under one coherent use}

We can list the labels of potential answers without listing the addresses in a quantum query. Including
even the positions never reached lets us fix the entire list before the first call, independently of when
the adversary stops.

Let $d_*=\max(2,l(\max(1,Q)))$, $J_*=2^{d_*}$. Thus $Q\le J_*\le2^H$ and $J_*\le4\max(1,Q)$. For every
user we presample $J_*$ independent response tables $X$ and their public images and labels. Each call
consumes a position for \textbf{all} users, regardless of support, control or disclosure. Up to $Q$ headers per user can
likewise be prepared. Unused positions are private. In the real game $\mathsf R$ nothing at a position
affects an earlier invocation.

For any final retained triple recompute its label from its submitted $V$. It is \textbf{old} if the label
occurs at any of the $J_*$ positions of that user, and \textbf{fresh} otherwise. Let $F$ denote existence of
a fresh triple and select the first such triple. This selection uses public checks, all potential labels,
final order and disclosure indices only. It ignores every later classification test, even on repeated labels.
A star marks the selected triple and its recomputations. Let $M_f$ denote $F$ with (14) false at the
selected user, and set
\[
                   \Phi=\mathbf 1_F-2\mathbf 1_{M_f}.
\]
In $\mathsf R$, $F$ implies matching failure, since every genuine answer has its position's label. Thus
$\Pr_{\mathsf R}(F)\le\epsilon$. The reverse implication need not hold: two old outputs might compete for
one call. We account for such failures here and use the upper bound on freshness in \S9.

\subsection{What one gate can reveal}

A candidate response can determine the hidden intercept even when the computation sees only its image.
For a fixed user and a possible invocation we need two estimates, one for an absent response and one for a
response restricted to a single digit value. Write
\[
             \zeta_0=2^g/P^a,\qquad \zeta=2^{1+2g-a}.
\]
For any projected computation of squared norm at most one, suppose the computation and a single classical
candidate decoder use $X_0$ only via $AX_0$. Fix all other independent data. For each public image a
specified candidate header, message and exact response determine \textbf{one} intercept. Hence summing the
common subprobability of credited outcomes over all intercepts at that image costs at most one. There are at
most $2^g$ images. Division by $P^a$ gives $\zeta_0$ as an average bound. It need not hold at each image.

Next choose a nonconstant digit position $l$ and let the response on an input subspace use a fixed digit $d'$
there, allowing also components making no use of that user's response. All other columns are fixed. The
header depends on these two columns only through their public images, and the entire restricted gate uses at
most
\[
                  AX_0,\quad AX_l,\quad Z=X_0+d'X_l . \tag{17}
\]
This holds for controls depending on the would-be signature. The digit may itself be fixed by the public
images and the other fixed data. At a fixed view (17), a candidate with a different digit $d''$ and exact
response determines both columns. Subtract $Z$ and the known contributions to get $(d''-d')X_l$ over the
integers and then recover $X_0$. Even an even difference works. There are at most $2^{2g}(P+C)^a$ views. As
above, for each view, disjointness of the credited outcomes for different pairs bounds their summed mass by
one. Averaging gives
\[
       \frac{2^{2g}(P+C)^a}{P^a2^a}\le\zeta
\]
since $(1+C/P)^a\le1/(1-aC/P)\le2$. The first inequality follows by expanding the power and bounding the
binomial coefficients by $a^j$. Only the success comparison can use more than the view and the fixed data.

\textbf{Interference.} A coherent query need not stay in any one digit class. To combine the classwise
bounds without measuring the query, fix the past classical history, independent tapes and keys at a reached call. The
current table at the chosen user is fresh. Purify the input to $\psi$ if necessary. For fixed actual tables
let $U_c$ be the clean gate. Later operations have no further access to the hidden columns of this position.
For final classical outcomes $o'$ they define positive operators $E_{o'}$ on the post-call system summing to
identity. Indeed along each later measurement path multiply its linear maps including square roots of
classical probabilities, then sum $K^\dagger K$ over paths ending at that outcome. Completeness gives the
identity after adding failure. This includes adaptive later signing and disclosures. Public header data from
this call used in a candidate decoder can be held fixed at each view.

For orthogonal input projections $\Pi_j$ summing to identity, Cauchy--Schwarz gives
\[
 \|E_{o'}^{1/2}U_c\psi\|^2
 \ \le\ s_0\sum_{j=1}^{s_0}
          \|E_{o'}^{1/2}U_c\Pi_j\psi\|^2 . \tag{18}
\]
We sum over credited outcomes for each fixed actual table. Nonnegativity on the right lets us enlarge
the outcome set for each part separately to success of its \textbf{own} decoder, provided every credited
outcome implies success of that decoder. Only then do we average. Each summand can fix different other
columns and use (17), giving at most $s_0^2\zeta$ if there are $s_0$ parts with that
bound. The projected input and restricted gate must be fixed by the allowed view and independent data on that
part. All partitions below have this property. No projection is performed. We never condition the fresh table
on the final outcome, absence of a collision, exactness of a response, or eventual corruption. For a call not
reached the corresponding reached-call estimate has zero credit.

\subsection{A real relation test}

Test $D_R$ obtains $(A,\bar u_o)$ for each user on disjoint challenge columns, generating the rest locally.
It withholds all responses while simulating the real game and scanning for at most one relation in the
following fixed order.

\begin{enumerate}
\item Compare potential labels within each user. Equal labels with different $V$ give a hash relation. Equal
$V$ with different intercepts give a relation by subtracting the intercepts. Any exact intercept repeats are
covered separately by $N\binom{J_*}{2}P^{-a}$. When a tie is needed use the earliest position.
\item For an old retained triple compare $V$ to the designated table. A difference gives a hash relation.
Otherwise a response different from (15) \textbf{for the submitted header and message} gives the relation of
\S6. For a reached position, unequal headers with identical header hash also give a hash relation.
\item On $M_f$ the test computes $P_o^*$ at the selected triple. It selects this relation if $u_o=\bar u_o$ and the norm is
bounded. Then $C_o^*=AP_o^*$ and (10), (16) give the nonzero relation
\[
          \big(x_L^*+P_o^*x_R^*,-1\big)\quad\text{on }(A,\bar u_o).
\]
\end{enumerate}

Off the event of any exceptional outer key in \S3.3, the scan covers $M_f$ by some selection, even in the
presence of repeats. The exceptional event costs at most $N\omega$ and need never be tested. All the bounds
are at most $U$ by (5), (10) and $\sqrt{(2BL)^2+1}\le U$. If nothing was selected and the first user's $\bar
u_o$ is zero, select its unit relation. The \S2 test with selection probability $p_R$ therefore satisfies
\[
                       g_R\ge\lambda p_R,\qquad p_R\ge\delta . \tag{19}
\]
The second inequality follows from the entire event $\bar u_o=0$ for the first user, including runs with an
earlier selection. This refers to the original unconditioned challenge column regardless of whether key
generation replaced it. The test uses no information about input weights.

\subsection{Accounting for the remaining old triples}

Consider matching failure with no fresh triple, no selection and no repeated intercept. All the old outputs
then have the correct $V$ and an exact response for their submitted body. For each case below use the first
eligible candidate in output order based on public checks, the never-disclosed set, position data through the
public images and the stated conditions. None of the decoders checks whether a response is exact. The cases
describe subsets of the paths just specified. The probability estimates are \textbf{unconditional} by the
enlargement in (18).

\begin{itemize}
\item \textbf{Unused position.} For each position stop with zero credit if it is reached. Otherwise take the
first matching output. Only the intercept image is available, costing $NJ_*\zeta_0$ in total. No conditioning
on when the adversary stops is necessary.
\item \textbf{Changed header at a reached position.} With no selected relation, a different header has a
different digest. For each changed digit take the first matching output with that digit changed. The original
digit is constant over the entire message space and fixed by the images and other data. Thus (17) applies
to the whole gate at cost $NQ l_H\zeta$.
\item \textbf{Distinct messages at one user and invocation.} After the preceding cases every header is the
designated reached header. Distinct exact outputs here must have different messages. For any differing digit
partition the input by its value at this user, assigning all other users and invalid components to part zero.
On each part take the first matching output with a different digit from that part. Two distinct values ensure
existence for every part. The interference bound (18) and the count in (17) give $NQ l_m C^2\zeta$.
\item \textbf{Distinct users at one invocation.} For each pair partition into the first user's input and its
complement. On each part one user's response is absent. Its decoder selects the first output with the
absent user's actual header. The intercept estimate and (18) give $4Q\binom N2\zeta_0$.
\item \textbf{Blocked or unsupported input.} Fix $c,u,m_*$ for the estimate. In a modified gate replace
the answer at just $(u,m_*)$ by the fixed failure answer. Where blocked with the actual signature, this is
identical. Where the input weight was zero, the post-call state is identical. Consequently the probability
being charged is bounded by that of an exact output with the actual header and $m_*$ in the modified
experiment, dropping the blocking and support requirements. This is pointwise for each fixed history and
tape. Partition this user's other messages by the first differing digit from $m_*$ and its value. Assign the
replaced component and all other users and invalid inputs to any one part. There are at most $l_m(C-1)$
parts. Each uses (17) for the indicated digit, with no direct response on the replaced component. The
first matching output for $m_*$ has a different digit on every part. Equations (17)--(18) and a statistical
union over messages give $NQ2^n l_m^2(C-1)^2\zeta$. No algorithm enumerates this set or tests support.
\end{itemize}

In the absence of these cases the label positions give the required injection. Including the intercept repeat
allowance, the statistical cost is bounded by
\[
\begin{aligned}
 \eta_{\rm old}={}&N\binom{J_*}{2}P^{-a}+NJ_*\zeta_0+
     4Q\binom N2\zeta_0\\
 &+NQ\big(l_H+l_m C^2+2^n l_m^2(C-1)^2\big)\zeta\ \le\eta-2N\omega .
\end{aligned}
\]
Indeed $2^n\zeta\le\delta^{7}$, $\zeta_0,P^{-a}\le\delta^{7}$, $J_*\le4(Q+1)$, $l_H,l_m\le g$, $C\le g^2$,
and (6) applies. This argument has no output-list-length loss.

The contribution of $F$ is $\mathbb E_{\mathsf R}\Phi+2\Pr_{\mathsf R}(M_f)$. Selections covering $M_f$ and
those needed for failure without $F$ are on disjoint events. Including at most $2N\omega$ for missed $M_f$
cases gives
\[
          \epsilon\le 2p_R+\mathbb E_{\mathsf R}\Phi+\eta . \tag{20}
\]

\section{Exchanging the outer secret without changing a coherent gate}

In the pairing below, the two payoffs in (20) have nonpositive sum unless both outer secrets accept the selected output.
To make the two choices compatible with the same answers, we first change how the signer draws two scalars.
Game $\mathsf S$ retains the free $r_0$ and all other real preparations except for $b,y$ in (14).
With one uniform $s_\star$ shared across all users and times and independent $e_0,e_1\gets\chi$ per
position, the new rule is
\[
 b=s_\star^Tv+e_0-e_1,\qquad y=s_o^Tv+jb+e_j . \tag{21}
\]
The real signing backup rule still applies, but only \textbf{after} (21). All symbols in (21) refer to
pre-backup values. The table label $t$ is unchanged.

\subsection{One decision comparison}

Test $D_S$ needs to receive a column where the signer would have computed a syndrome. It prepares all
potential tables locally and replaces each user's uniform inner matrices by encodings of bypass one with
all other bits zero, using difference masks. This costs at most $Nig\delta^4$ on
either side by \S2 since the free-order games use only the public matrices. On every field the inner bit is
now one and the lift reads only the bypass bit, so its norm is deterministically at most $L$. Reverse the
order of $r_0,v$ by \S4.2, for $3NQ\delta^3$ per endpoint. The sum on each side is at most $\eta$. In
particular the table label, field, inner public evaluation and lift are available before any use of the
challenge pair.

For each position use a fresh challenge pair $(v,B_v)$, open $J_i r_0=v-u_i$, draw just a local $e_j$ and set
\[
 b=\begin{cases}B_v+e_0&j=0,\\B_v-e_1&j=1,\end{cases}
 \qquad y=s_o^Tv+jb+e_j. \tag{22}
\]
Under LWE the independent symmetric challenge error provides $-e_1$ for $j=0$ or $e_0$ for $j=1$. This
realizes (21) in the reversed order. Under uniform, $b$ is uniform independent of the local error. The rest
of the header, all responses and all disclosures are executable. Output one with probability $(1-\Phi)/2$.
Its signed gap is half the reversed uniform payoff minus half the reversed LWE payoff. Including both
statistical changes gives
\[
             \mathbb E_{\mathsf R}\Phi
       \le 2g_S+\mathbb E_{\mathsf S}\Phi+4\eta . \tag{23}
\]

\subsection{The stopped comparison}

Let $\mathcal P$ denote $F$ with $|b^*-s_\star^T v^*|_q\le2E$. We prove
\[
                \mathbb E_{\mathsf S}\Phi\le
                  \Pr_{\mathsf S}(\mathcal P)+3\eta . \tag{24}
\]
The two keys would be distinguishable on disclosure. For each fixed user we therefore restrict the payoff
and event to selection at that user and stop with zero credit immediately before its first disclosure.
This restriction is exact because a disclosed user cannot be selected. At that user we use $\bar u_o$
unconditionally, remove the backup branch and draw outer openings from the public reference conditional law.
An empty fiber stops both comparisons with zero credit. The cost is at most $\omega+Q\delta^6$. Indeed
on the simultaneous good event of \S3.3 there was no key change or backup, every opening has a bounded
enabled lift, and \S4 applies. On its complement charge the full probability once. This comparison leaves the
original unconditioned mask distribution on the modified side. Omit key checks which always pass on generated
keys. Forget its outer masks and replace its $o$ outer input matrices by independent uniform ones at cost
$og\delta^4$. The image estimate averages over $A$ with all table, hash and other auxiliary uses of $A$
permitted. This comparison retains the outer scalar secret and bit for the payoff. Only masks were forgotten.
This comparison is used only in the proof, never by a decision test.

Fix $s_\star$ and apply the measure-preserving involution to that one user's key
\[
                 (s_o,j)\longmapsto(s_o+(2j-1)s_\star,1-j).
\]
The two errors stay in index order. For $j=0$,
$(s_o-s_\star)^Tv+b+e_1=s_o^Tv+e_0$ and the reverse identity holds for $j=1$. The header, public solution
law, affine table and the \textbf{complete} map (15) agree. All controls and every other user's signing and
disclosure data therefore give the same gates and classical replies. Induction up to the stop pairs the
quantum histories, including any adaptive choice of target.

The output selection is common to the paired runs. If both secret choices pass (14) on that output, subtract
the two small residuals to obtain $\mathcal P$. Otherwise the paired payoffs sum to at most zero. With no
selected output both are zero. Thus the restricted expected payoff is at most the restricted event
probability in the stopped comparison. Restoring the laws costs twice their distance for the payoff and
once for the event. Summing disjoint target contributions in the original experiment costs at most
$3N(\omega+Q\delta^6+og\delta^4)\le3\eta$. This proves (24) without any computational user guess.

\section{Projecting the first fresh output}

The alignment event in (24) refers to a secret the decision test will not know. To test for alignment
indirectly we need a short representation of the submitted syndrome. A rejected inner test will give
precisely such a representation; a valid full opening for a fresh label will instead give a relation.

For each user we assign its $J_*$ potential labels, including unused positions, to addresses of length $d_*$
in chronological order starting at zero. Address mode needs just the address strings. In the array modes
we encode the openings of \S5.1 in direct or local format, with each user's own $W$ and digest.
The lists, public array matrices and parameters determine all these strings without the private test coins.
On $F$ the selected label lies outside the entire list for its user.

\subsection{Comparing the two field distributions}

Write $\mathsf I$ for $\mathsf S$ with (13) at each of the $NQ$ positions using the prepared record of that
user and position. All fields share one fresh uniform $\theta$, independent of $s_\star$. Write
$\mathsf I_0$ for the same field change starting in $\mathsf R$, with ordinary uniform $b$ and the ordinary
outer error. In both games the public inner matrices are still uniform and the signing order is free $r_0$
first.

Two tests each use $NQm_\pi$ challenge columns, transposed in blocks for $M_t$. Translate each response block
by the known packed offset in (13). Under uniform this leaves independent uniform fields even conditional on
the lists. Under LWE it gives (13). Neither test needs $\theta$.

\begin{itemize}
\item $D_I$ samples $s_\star$ locally, uses (21) and returns the complement of $\mathcal P$.
\item $D_J$ uses the real scalar rule and returns $\mathbf 1_F$.
\end{itemize}

With the signed convention,
\[
\begin{aligned}
 \Pr_{\mathsf S}(\mathcal P)&=g_I+\Pr_{\mathsf I}(\mathcal P),\\
 \Pr_{\mathsf I_0}(F)&=g_J+\Pr_{\mathsf R}(F)\le g_J+\epsilon.
\end{aligned}\tag{25}
\]
The four reference games in these comparisons all draw $r_0$ before computing $v$, have uniform public inner
inputs, and use the same label rule. Only the executable simulations of \S\S8.1 and 9.3 need inner lifts and
the reverse sampling order.

\begin{center}
\small
\begin{tabular}{@{}cccc@{}}
\toprule
Reference game & Field $\tau$ & Scalars $b,y$ & Event used for the field change \\
\midrule
$\mathsf R$ & uniform & real signing & $F$ \\
$\mathsf I_0$ & (13) & real signing & $F$ \\
$\mathsf S$ & uniform & (21) & $\mathcal P$ \\
$\mathsf I$ & (13) & (21) & $\mathcal P$ \\
\bottomrule
\end{tabular}
\end{center}

Both tests have all retained keys. The two rows with real signing scalars serve a different purpose from
the other two: the second identity in (25) will bound false positives at the uniform endpoint.

\subsection{Full validity and private rejection}

In $\mathsf I$ define $\mathcal V$ at the selected triple as follows. In address mode let it be false. In
direct mode require a fully valid decoded opening at dimension $d_*$ under the target digest, with syntax,
padding and (12) checked in full. In local mode require success of the deterministic full decoder in \S5.5 at
the submitted label, with that same dimension and digest. All these decisions may use the shared $\theta$.

For $D_B$ simulate $\mathsf I$ with known $s_\star,\theta$, using disjoint challenge columns for the $W$
matrices, withholding the responses. Outside $\mathcal P\cap\mathcal V$ return zero. On that event compare
the obtained opening with the prepared one at the \textbf{decoded address} of the same user. The labels
differ by freshness. Section 5.1 and the relation test imply
\[
                 \lambda\Pr_{\mathsf I}(\mathcal P\cap\mathcal V)\le g_B .  \tag{26}
\]
In address mode run the simulation and return zero, so (26) holds with both sides zero.

We now draw the additional test randomness of \S5 independently per user and attach the fingerprint table,
fingerprint scalar images or full digest dictated by the mode. Write $f^*$ for the inner test's bit at
the selected triple using bypass zero, $d_*,\theta$ and those data. In $\mathsf I$ the uniform inner matrices
are independent of these new coins. Neither field construction, the interaction and public verification, nor
the selection and full decoding use the coins. Conditional on the entire execution, lists, $s_\star,\theta$
and selected output, the coins for the target are therefore still uniform. On $\mathcal P\mathbin{\backslash}\mathcal V$
the rejection probability is at least $3/4$ by \S5.2 or \S5.5. With $\alpha=4/3$,
\[
      \Pr_{\mathsf I}(\mathcal P)\le
            g_B/\lambda+\alpha\Pr_{\mathsf I}(\mathcal P,\ f^*=0). \tag{27}
\]
This is the last point at which we need independence of the test coins from the submission. We carry the
hidden data forward and transfer the joint event in (27) under the matrix change, without assuming that
independence survives programming.

\subsection{Executable projection test \texorpdfstring{$D_P$}{DP}}

The test allocates separate blocks of challenge columns to the pairs $(A_i,u_i)$. It withholds the
corresponding response row and scalar $(B_A,B_u)$ at each user until the last step. Independent further
columns from the same instance supply the $NQ$ positions. In the LWE law the common secret for all these blocks is
$s_\star$.

The test prepares tables, $W$, lists, records, a shared $\theta$, fields, private test data and all actual outer keys
locally. It programs the inner inputs by (8) with bypass zero, $d_*,\theta$ and the chosen mode data, using
difference masks. At each prepared label and issued field the inner bit is one deterministically. The test
computes the lifts $P_i$ for these positions. If any norm exceeds $L$, it flags zero credit and runs one
simulation with ordinary signing on the generated keys, ignoring the result. Otherwise it uses the fresh pairs $(v,B_v)$ and
(22), opening $J_i r_0=v-u_i$ with the full inner lift. Outer signing still includes the backup rule;
header generation and coherent responses proceed as usual. The keys needed on disclosure are available
throughout. Testing $\|P_i\|\le L$ is exact by positive semidefiniteness of $L^2I-P_i^TP_i$, e.g. rational
symmetric elimination with a zero diagonal requiring a zero row.

Selection follows only the fixed public rule for $F$. The test requires $F$, $f^*=0$, no flag and a bounded
final lift $P_i^*$. For this submission (10) gives
\[
  \rho=(r_0^*)_L+P_i^*(r_0^*)_R,\quad v^*=u_i+A_i\rho,
  \qquad \|(\rho,1)\|\le U .
\]
On failure of any requirement return zero. Otherwise use the reserved responses of the selected user and
return one just when
\[
             |b^*-B_u-B_A\rho|_q\le T_P,\qquad T_P=2E+8nU . \tag{28}
\]
The test does not need the common secret or the alignment predicate in $\mathcal P$.

\subsection{Comparing complete preparations at the two endpoints}

The reference games generate the syndrome from an opening. The executable test does the reverse. Before (28)
we compare its LWE execution with $\mathsf I$ and its uniform execution with $\mathsf
I_0$, leaving the reserved responses unused at both endpoints. In the LWE comparison we include the common
secret as an auxiliary variable; conditional on it the fresh position errors remain independent.

\begin{enumerate}
\item \textbf{Programming in free order.} With the hidden data of \S9.2 still present, including the test
randomness, the change from uniform to programmed inner inputs costs $Nig\delta^4$. Indeed $A_i$ is uniform independently of the
lists, field coins and these bits. The free-order interaction only uses the public matrices. We compare their
marginals jointly with the specified data. The masks themselves enter the analysis on the programmed side
only.
\item \textbf{Lift checks before reversal.} At cost at most $N\delta^2$ some base may fail \S3.3. Otherwise
condition on the individual binary images of the difference masks, hidden bits, base and independent data.
Every issued input and the law of the chosen final input are fixed independently of any remaining mask
randomness. This follows because the entire free-order quantum circuit, including its classical outcome
distribution, uses only those images and the fixed data. In particular no simulated answer has used a private
inner lift. Thus (9) applies to the $NQ$ preparations and, when present, the single publicly selected submission.
The additional probability of any bad norm is at most $(NQ+1)\delta^4$. There is no union bound over basis
messages or output lists. Attach zero credit for a bad preparation and for a bad selected lift. For the upper
bound on unflagged $F$ alone only the preparation check is needed.
\item \textbf{Reversal.} The issued records pass, so on good preparations $C_i=A_iP_i+G$. The augmented
experiment retains the masks and the final norm test. With all table and field data fixed first, \S4.2
allows the change to uniform $v$ and conditional $r_0$ at cost $3NQ\delta^3$. The public prefix is
uniform before any norm test. The syndrome bound holds simultaneously for all remaining columns and is
averaged with the bad-preparation paths assigned zero credit. At the LWE endpoint the scalar rule (21) is
realized by (22) conditional on the secret. At the uniform endpoint (22) realizes the ordinary independent
scalar. These identities precede the same deterministic backup check in both orders. On a replacement the
initial challenge column need no longer equal the final recomputed $v$. All further computations are common
processing of complete classical preparations and identical controlled gates.
\end{enumerate}

Adding the costs in this order gives
\[
            Nig\delta^4+N\delta^2+(NQ+1)\delta^4+3NQ\delta^3\le\eta
\]
by (6). In particular under LWE the mass meeting the preconditions of (28) \textbf{and} alignment
is at least $\Pr_{\mathsf I}(\mathcal P,f^*=0)-\eta$. Under uniform the mass of unflagged $F$ is at most
$\Pr_{\mathsf I_0}(F)+\eta$. These statements do not involve the reserved responses.

\subsection{The false-positive term}

Under LWE, conditional on the common secret and everything used in selection, the reserved errors of the
selected block are independent with the original law. Their inner product with $(\rho,1)$ has variance at
most $n^2U^2/2$. On alignment, (28) passes with probability at least $1-1/128\ge\lambda$. Under uniform, even
fixing $B_A$, the selected $B_u$ remains independently uniform. The conditional pass probability is
$(2T_P+1)/q\le\beta$ by $U\ge4n$ and $q\ge4096nU$. We pay this probability only on an unflagged $F$.
Multiplying by the mass of that event and using (25) gives
\[
 \begin{aligned}
  g_P &\ge \lambda\big(\Pr_{\mathsf I}(\mathcal P,f^*=0)-\eta\big)
                 -\beta(\epsilon+g_J+\eta),\\
  \lambda\Pr_{\mathsf I}(\mathcal P,f^*=0)
     &\le g_P+\beta(\epsilon+g_J)+2\eta .
\end{aligned}\tag{29}
\]
Dropping the event factor from uniform acceptance would have left a constant error. The return comparison
uses an efficient event at both endpoints even if testing matching itself is infeasible.

\section{One execution, signed mixture and zero additive error}

The uniform false positives return a fraction of the original failure probability to the right-hand
side. Moving that fraction to the left changes the coefficient, not the additive error. Equations (20),
(23) and (24) together cost $8\eta$. Substitution of (25)--(29) and multiplication by $\lambda$ give,
with all gaps still signed,
\[
 (\lambda-\alpha\beta)\epsilon
 \le 2\lambda p_R+2\lambda g_S+\lambda g_I+g_B+
                  \alpha g_P+\alpha\beta g_J+12\eta . \tag{30}
\]
Indeed $8\lambda+2\alpha<12$. The use of all potential labels in \S7 eliminates any additional fresh-label
probability factor.

The decision algorithm draws nine fair bits before running the adversary. The count column partitions
the 512 outcomes among the tests. Only the selected test runs, once. The algorithm independently retains
its output with the indicated dyadic probability and returns zero otherwise. The five extra choices for
the real relation test beyond twice 69 will pay for the statistical errors in (30).

\begin{center}
\small
\begin{tabular}{@{}lrcll@{}}
\toprule
Test & Count & Keep & Columns & Output before keep \\
\midrule
$D_R$ & 143 & $1$ & $N(a+1)$ & real relation test \\
$D_S$ & 138 & $\lambda$ & $NQ$ & bit of mean $(1-\Phi)/2$ \\
$D_I$ & 69 & $\lambda$ & $NQm_\pi$ & complement of $\mathcal P$ \\
$D_B$ & 69 & $1$ & $Na_W$ & array relation test \\
$D_P$ & 92 & $1$ & $N(a+1)+NQ$ & gated test (28) \\
$D_J$ & 1 & $92/128$ & $NQm_\pi$ & $F$ \\
\bottomrule
\end{tabular}
\end{center}
Thus a single instance of $N\max\{a+1+Q,\ Qm_\pi,\ a_W\}$ columns suffices. At full budget and $n=64$, the multiplier of $N$ is 302,465 in the default profile and 1,470,940,399,534,080 in the larger profile. Constant loss in advantage does not imply constant sample or simulation cost.

At $Q=0$ the maximum is $N(a+1)$ since $a_W\le4g$. The empty position blocks need no columns. Using (19) and (30),
\[
\begin{aligned}
 512g_{\mathcal D}
 &\ge69(\lambda-\alpha\beta)\epsilon+5\lambda p_R-828\eta\\
&\ge\frac{4301}{64}\epsilon+5\lambda\delta-828\delta^{3/2}
 \ \ge\ \frac{4301}{64}\epsilon.
\end{aligned} \tag{31}
\]
Here $69\alpha=92$, $69(\lambda-\alpha\beta)=4301/64$ and $\eta=\delta^{3/2}$. Since $g\ge1152$, we have
$828\sqrt{\delta}\le 5\lambda$. Thus $K=32768/4301<8$, and taking absolute advantage proves (1). The
slack comes from the zero column in the unconditioned input law, counted in (19) even if key generation
replaces it. The final additive term vanishes because this slack covers the sampling errors, not because
the intermediate laws coincide.

The simulation has one adversary runtime plus polynomial classical and reversible work. At most $NJ_*$
response tables, $NQ$ headers, and $N$ lists each taking $O(J_*\operatorname{poly}(n,H))$ work suffice. This
includes forming the local tables by enumeration, since $f^{O(m)}=n^{O(1)}$. Address mode can initialize the
full fingerprint capacity in polynomial time. The test can scan the final output, perform public checks and
retain the needed classical key data. No probabilistic choice of an execution among completed runs is used.
In particular there is no factor of $Q$ or $N$ on the adversary runtime or advantage.

\section{Hidden exclusions and the random-oracle boundary}

The optional games of blind unforgeability (BU) and strong blind unforgeability (sBU)~\cite{amrs} extend (2).
Before the calls, independently exclude each $(u,m)$ with a fixed efficiently specified dyadic probability,
consistently on repeat inputs. The game may instead index the hidden bits by $(u,m,\sigma)$ with the full
canonical signature. Excluded inputs receive the fixed failure answer of Section~1. A single
verifying output in the excluded set at a never-corrupted user violates matching. BU uses message exclusions
and sBU uses signature-indexed exclusions. In the signature-indexed case any call matching the exact
signature must test the same excluded triple. The random set here is a rule of a security experiment. The
scheme itself never consults that set. The dyadic probability has a polynomial number of binary places. We
allow no separate access to the random function in this variant.

For the statistical parts, fix the random truth table independently of all key and signing randomness. The
part of a call using a response in (17) can evaluate the control using only those data and the other fixed
columns. The modified gate argument for a blocked target is still pointwise. All header comparisons still
couple the complete gate. For the computational parts it suffices to simulate the \textbf{event bits and
relation selections} used in \S10, none of which reads the exclusions except through the signing calls. Even
the support condition need not be tested.

The full exclusion table may be too large to sample, but only low-degree moments enter the probabilities
that the decision tests need. At each address let $b_x$ denote the
single exclusion bit. For fixed private tapes each matrix entry of a signing gate is affine in the
appropriate $b_x$, since it selects one of two answers. Each application to a density matrix raises the total
polynomial degree in all the bits by at most two. Every intermediate measurement path can be kept
subnormalized, with outcome-dependent subsequent maps on that path. Maps independent of the exclusions do not
increase degree. Summing the final traces over credited paths and averaging classical randomness preserves
degree at most $2Q$. This holds at either law of any challenge and with all adaptive choices. Reduce $b_x^j$
to $b_x$ for $j>0$. Expectations are therefore exact with $\max(1,2Q)$-wise independent bits of the
prescribed bias.

To realize this independence we use a field of $2^s$ elements, where $s$ is the least power of two at least
the maximum of the fixed address bit width, the bias denominator exponent and 1. A deterministic polynomial
construction starts in the binary field with a distinguished element $a_1=1$ of
absolute trace one. In dimension $j$ use $\mathrm{Tr}_j(x)=\sum_{l=0}^{j-1}x^{2^l}$. Its value lies in the
binary field by squaring, and $\mathrm{Tr}_j(x^2+x)=0$. Thus $Z^2+Z+a_j$ has no root and is irreducible.
Adjoin its root $z$, using the basis $1,z$ over the preceding field. The other root is $z+1$, and
$z^{2^j}=z+1$ since the $2^j$ fixed elements of that Frobenius power are exactly the previous field. Hence
$a_{2j}=a_jz$ has trace $\mathrm{Tr}_j(a_j)=1$ by grouping the two halves of the trace sum. This constructs
the tower with polynomial arithmetic by recursive pair addition and multiplication and reduction by the
quadratic. The facts $x^{2^j}=x$ in the field of size $2^j$ and the root count follow from the multiplicative
group order and polynomial division.

Injectively pad addresses into this field. Evaluate a polynomial of degree less than $\max(1,2Q)$ with
independent uniform coefficients. At any number of distinct addresses up to that bound the evaluations are
independent uniform by interpolation, since the products of the linear factors for all but one address,
normalized at that address, give a basis for prescribing evaluations. Threshold the requisite bits of the
field representation to realize the dyadic bias. Evaluation and its reversible implementation cost polynomial
time. Thus the same single-execution bound holds in this hidden-exclusion game, without invoking a
random-function assumption. This argument uses fresh private signing tapes throughout.

\section{Serialization, scope and checks}

The address table affects the length of the verification key even when a signer answers only one call.
In contrast, the choice between a direct scan and local access changes the field carried by each signature.
We count both costs in bits before rounding any complete object to bytes.

Let $b_L=l(2BL+1)$, $b_R=l(2B+1)$ and $b_x=a b_L+g b_R$. Encode the two blocks using the containing integer
intervals $[-BL,BL]$ and $[-B,B]$, with the separate joint norm check. Store each outer mask entry as two
bits offset one, rejecting the unused code. Write $b_\tau=m_\pi(n+1)w$. Public parameters determine the mode
and the exact lengths. The verification key is an external argument of signing. There is no padding between
fields.
\[
\begin{aligned}
 |\sigma| &= b_Xg+b_\tau+2b_x+2w+a\,l(Y),\\
 |\mathrm{vk}| &= g\big(2a+2+a_W+(i+o)g\big),\\
 |\mathrm{sk}| &= o(1+2ag).
\end{aligned} \tag{32}
\]
The label, program results, $v$ and header digest are recomputed. An address-mode verification key includes
the matrix family for the full table capacity, even though its actual matrices are independent uniform. Only
a reduction ever assigns table contents.

\subsection{Concrete profiles}

Table~\ref{tab:sizes} gives whole-byte lengths, rounding each complete object up separately. For the first row $g=4032$, $a=40320$, $k=63$, $i=536390$, $T=16128$, $L=1392770903$, $B=10550$ and $U=29387466053301$. At $q=2^{63}$, the stateless budget is $2^{18}$ calls. The verification key occupies approximately 1.10~TB, of which the address blocks alone take 1,065,420,324,864 bytes. The retained key takes about 164~GB. The larger-budget profile at the same dimension uses direct access and its signature exceeds one decimal MB.

\begin{table}[htbp]
\centering\small
\caption{Concrete profiles. The cap applies separately to users and calls. The signature, verification key (VK) and retained key (SK) columns count bytes.}
\label{tab:sizes}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rlcrrrr@{}}
\toprule
$n$ & Mode & Cap & $q$ & Signature (B) & VK (B) & SK (B) \\
\midrule
64 & Address & $2^{18}$ & $2^{63}$ & 766,104 & 1,098,249,353,712 & 163,911,444,985 \\
64 & Direct & $2^{36}$ & $2^{86}$ & 16,374,734 & 84,141,630,816 & 416,921,395,889 \\
256 & Address & $2^{24}$ & $2^{70}$ & 5,335,707 & 1,349,780,120,375,680 & 14,387,265,538,241 \\
256 & Direct & $2^{64}$ & $2^{96}$ & 499,726,296 & 7,438,690,424,832 & 37,110,027,389,953 \\
\bottomrule
\end{tabular*}

\medskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}
\toprule
$n$ & $H$ & $w$ & $p$ & $m_\pi$ & Signature bits & VK bits & SK bits \\
\midrule
64 & 18 & 63 & 49 & 1 & 6,128,829 & 8,785,994,829,696 & 1,311,291,559,873 \\
64 & 36 & 86 & 72 & 21,405 & 130,997,866 & 673,133,046,528 & 3,335,371,167,105 \\
256 & 24 & 70 & 52 & 1 & 42,685,650 & 10,798,240,963,005,440 & 115,098,124,305,921 \\
256 & 64 & 96 & 78 & 158,800 & 3,997,810,368 & 59,509,523,398,656 & 296,880,219,119,617 \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Canonical byte encoding.}
Concatenate $(V,\tau,r_0,b,y,x,\gamma)$ in this order. The default $n=64$ lengths are respectively $923{,}328$, $4{,}095$, $1{,}874{,}880$, $63$, $63$, $1{,}874{,}880$ and $1{,}451{,}520$ bits. The table $V$ has 229 columns. Pack bit $j$ (numbered from zero) into position $j\bmod 8$, low bit first, of byte $1+\lfloor j/8\rfloor$. For $s_\sigma=|\sigma|$ require exactly $\lceil s_\sigma/8\rceil$ bytes and set every unused high bit to zero. This last step is external to the mathematical bit string; neither internal hashes nor the local test's record padding change.

\begin{samepage}
The default has 6,128,829 meaningful bits, hence \textbf{766,104 bytes}. Byte 766,104 contains five data bits in positions 0 through 4. Its three unused bits in positions 5 through 7 \textbf{must be canonical zero (\texttt{000})}. \textsf{Verify} rejects any nonzero padding bits: in this profile it rejects if \texttt{(last\_byte \& 0xE0) != 0}. It also rejects truncated or extended encodings. It never clears the offending bits and continues. Thus each accepted bit string has exactly one accepted byte encoding, as required for strong unforgeability.
\par
\end{samepage}

\subsection{Asymptotic profile and finite checks}

Eventually both budgets select local access. The keys then have $\Theta(g^3)$ bits each. The table costs $\Theta(n^2 h)$ bits and the openings, scalars and response together cost $\Theta(nh^2)$ bits. The field costs $\Theta(n s_f Z)$ since $p=\Theta(w)$. In particular $Z=\Theta((D_1+1)f^{3m-1})$. To see the scale of this polynomial, use
\[
  m=(6+o(1))h/\log_2 h,\qquad
  l(64(m+1)(D_1+1))=(3+o(1))\log_2 h.
\]
Rounding the latter length up to a power of two costs a factor of less than two. The term $(3m-1)s_f$ therefore contributes between $(54-o(1))h$ and $(108+o(1))h$ to the binary logarithm of the length. The extra factor $n$ adds one to the exponent; the remaining factors are subpolynomial. Table~\ref{tab:local} records the resulting envelope, not a claim that either endpoint is attained. For example, at $n=2^{216}$ the default rule yields $w=909$ and $l(m_\pi)=16685$ by symbolic arithmetic.

\begin{table}[htbp]
\centering\small
\caption{Eventual local algebraic profile, both budgets. Lengths are in bits. The last row applies only within the stated evaluation-and-opening architecture of Appendix~A.}
\label{tab:local}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Asymptotic bounds \\
\midrule
Field and full signature & $n^{55-o(1)}\le |\tau|\le |\sigma|\le n^{109+o(1)}$ \\
Each key & $\Theta(n^3\log^3 n)$ \\
Modulus chosen in Section~2 & $\Omega(n^3h^3)\le q\le O(n^3h^{39})$ \\
Restricted modulus obstruction & $q=\Omega(n^3\sqrt w)$ \\
\bottomrule
\end{tabular}
\end{table}

The command \texttt{python3 -I -B verify.py} runs 27 deterministic finite checks. They cover the three
parameter branches, all 256 possibilities for the last byte of the default encoding, reduced algebraic and
coherent examples, two interpolation geometries, a fully enumerated small partial-sum table and the signed
mixture. They do not generate full keys, mechanically prove security or replace independent review.

\newpage
\appendix
\section{The model for the modulus claim}

Reducing the number of reads in the inner test leaves a question about the outer evaluator. Even if it
reads each bit only once, how small can its actual integer lift be? We retain the construction's notation,
with $g=nw$, $w=\Theta(\log n)$, $q=2^w>2E$, $a=10g$ and $E=n^2$. The lower bound assumes the following
operations.

\begin{enumerate}
\item The outer predicate (14) scans the secret bits in the fixed public order of \S6.1, then reads the
selector. At a given level only the accumulated residue distinguishes the states. In particular, on the parity
input the active bits occur in increasing coordinate order, and the two parity states, when both reachable,
differ only by residues $0$ and $q/2$. Its branching program uses (8), terminals $0,G$, deterministic ternary digit
decompositions satisfying $G\mathsf{Dig}(D)=D$ and $\mathsf{Dig}(0)=0$. Each secret bit has its own matrix
$V_j=A R_j+\xi_jG$ with independent difference masks as in \S3. Public computations on the same input matrix
use the same digit map, fixed independently of the fresh block $V_j$ at each backward step.
The program merges equal states, and the public evaluator uses the indicated
bit-by-bit recursion. No algebraic replacement of an entire parity computation by a new gate is assumed.
\item The true-path integer lift is the sum in (8), without reducing or changing its representative. A common
bound $L$ on its operator norm is required with all but negligible probability over keys for every outer
input, including false outputs. Even a separate guarantee with negligible failure probability for the single
fixed input in Appendix~B suffices.
\item The weighted ball has shape $\|x_L\|^2/L^2+\|x_R\|^2\le B^2$, and supports the digit fallback using the
stacked map $z\mapsto(-Pz,z)$ on all ordinary syndrome digits. The common norm bound $U$ covers $x_L+Px_R$
throughout the integer ball, independently of the particular syndrome. The uniform scalar comparison has
radius at least $c_1 nU$ for a fixed $c_1>0$ and must have conditional false acceptance at most a constant
$\beta<1$ on a uniform scalar. These are the full-ball and variance-based interval requirements of
Sections~2, 4 and 9.
\end{enumerate}

Only within the stated evaluation-and-opening architecture do we claim the following necessary bounds:
\[
                 L=\Omega(n^{3/2}),\qquad
                 q=\Omega(n^3\sqrt w).
\]
The last bound and the upper bound in Section~2 agree in the power of $n$. The first bound follows from the
actual lift distribution. Merely substituting a chosen sufficient bound for $L$ would not prove necessity.

\section{A parity input forces dense digits}

One input isolates the cost of a read from the cost of repetition. With $v=(q/2,\ldots,q/2)$ and $b=y=0$,
(14) accepts exactly even parity of the $n$ low secret bits. All
other reads have identical children and contribute zero. Starting from the terminal pair $(G,0)$ and
processing active bits backwards, let $D$ be the even-state matrix minus the odd-state matrix. Initially
$D=G$. At an active bit the two states swap their children, so
\[
\begin{gathered}
  K_+=\mathsf{Dig}(D),\quad K_-=\mathsf{Dig}(-D),\quad H_D=K_- - K_+,\\
  D_{\rm next}=D+V H_D,\qquad G H_D=-2D.
\end{gathered}\tag{A}
\]
The path uses one of $K_+,K_-$. For the first bit in forward order the root may have just one state. Only the
incoming pair of child matrices matters there. The other states are reachable at the remaining active levels.
Inactive reads leave the matrices unchanged. This uses $\mathsf{Dig}(0)=0$, which follows from the zero carry
on an all-zero column in \S3.1.

For the density calculation alone we compare with independent uniform public blocks, conditional on the
secret bits. At each backward step $V$ is still fresh conditional on the later blocks that gave $D$.

\subsection{Rank modulo two}

Let $r_0=\lceil n/2\rceil$ and suppose $\bar D$ has row rank at least $r_0$ over the binary field, bars
denoting reduction. This holds initially. Put $S=\operatorname{rowspan}(\bar H_D)$, of dimension $r$. Write
$d$ for the rank of the rows of $\bar D$ projected to the quotient by $S$. Then $d+r\ge r_0$. The random
addition has independent uniform rows in $S$. Invertible row operations chosen from $\bar D,S$ make the
first $d$ rows independent in the quotient and the rest zero there. The added rows remain
independent uniform in $S$. Thus the rank after the update is $d$ plus the rank of an $(n-d)$ by $r$ matrix
of independent fair bits, in any basis of $S$.

If $d<r_0$, just its first $r_0-d$ columns fail to be independent with probability at most $2^{r_0-n}$, by a
union over nonzero binary combinations. For $d\ge r_0$ no failure is possible. A union over all steps bounds
the probability of ever losing the rank condition by $n2^{r_0-n}$.

\subsection{Counting sparse lifts of a difference}

When the rank condition holds, $D$ has an $r_0$-square minor of odd determinant, invertible modulo $q$. Thus
the row span of $-2D$ over the ring has at least $(q/2)^{r_0}$ values by projection to the minor's columns.
By (A) this span is contained in the row span of $H_D$. Each uniform row multiplied by $H_D$ is uniform on
its row span, by equal fibers. In consequence the largest probability of any next matrix, conditional on this
$D$, is at most $2^{-(w-1)nr_0}$.

Let $s_0=\lfloor n^2/16\rfloor$. There are at most $(1+2g^2)^{s_0}$ ternary $g$ by $g$ matrices with at most
$s_0$ nonzeros. List positions and signs, padding with a blank symbol. Each gives just one matrix under $G$.
Thus the probability that either sign of $D_{\rm next}$ has any such decomposition is at most
\[
                 2(1+2g^2)^{s_0}\,2^{-(w-1)nr_0}. \tag{B}
\]
This is $2^{-\Omega(n^2w)}$ since $w>2\log_2 n$, $\log_2(1+2g^2)=2\log_2 n+O(\log\log n)$ and $r_0\ge n/2$.
Summing over steps shows that, except with negligible probability, each of the $n-1$ active reads above the last one has
squared Frobenius norm greater than $s_0$ for its digit matrix, whichever sign the path uses.

For the real programmed blocks, the joint comparison of the base, public matrices and bits costs at most
$og\delta^4$ by \S2. The dense-digit event depends only on these data. It still holds with all but negligible
probability. This transfer does not substitute uniform matrices in a formula involving private masks.

\section{The lift and modulus bounds}

Density is a public event, but the norm of the lift depends on the private masks. We therefore work under
the real mask law and require the good base from \S3.3, losing at most $\delta^2$. We condition on
this base, all individual binary images and all secret bits, on data satisfying the dense-digit property. All
digit matrices on the path are now fixed. The conditional distributions of the constituent binary columns are
independent. Every marginal bit in each column has probability in $[1/4,3/4]$ by the one-coordinate
conditional bound there. Hence the trace of the covariance of a difference column is at least $a/4$, by
adding variances of its two independent constituents. This step uses no independence among coordinates of one
column.

Write $P=\sum_j R_jK_j$ on this path. For fixed $K_j$ a column of $R_j$ contributes its outer product with a
row of $K_j$. Centering the independent columns kills the cross terms in expected squared Frobenius norm.
Thus conditionally,
\[
 \mathbb E\|P\|_F^2\ \ge\ \mathbb E\|P-\mathbb E P\|_F^2
 \ \ge\ \frac a4\sum_j\|K_j\|_F^2
 \ \ge\ \frac a4(n-1)s_0 .
\]
Since there are $g$ columns, $\|P\|^2\ge\|P\|_F^2/g$. Averaging over the conditioning gives $\mathbb
E\|P\|^2=\Omega(n^3)$. The norm always has the polynomial upper bound $(g+1)\sqrt{ag}\,g$ by the entry bounds
alone. A negligible exceptional probability therefore contributes $o(1)$ to this moment. A bound $L$ of the
required kind must be $\Omega(n^{3/2})$. The same argument can be restricted to either parity of the secret
since the comparison was uniform for each bit string.

All-one digits occur for the syndrome with all coordinates $q-1$, so the right block of the required fallback
forces $B\ge\sqrt g$. The ball contains $(\lfloor BL\rfloor e_1,0)$, so $U\ge\lfloor BL\rfloor$. For an
integer interval radius $t_0$, the uniform scalar passes with probability $\min(1,(2t_0+1)/q)$. With $t_0\ge
c_1nU$ and $\beta<1$ the stated bound on $q$ follows.

This matches the exponent within the stated evaluation-and-opening architecture of Appendix~A. A different outer evaluator, a new representative of the lift,
a bound covering only a special distribution of inputs, a different opening geometry, or a different decision
comparison can fall outside it. The additional power of $n$ in the quartic profile~\cite{PW27sig4} arose in an inner scan.
The parity argument does not require that scan.

\section{Signature size and the address tradeoff}

The modulus bound alone does not tell us how many bits a verifier must receive. Within the stated
evaluation-and-opening architecture, a compression bound depends on which operations the shorter format
preserves. Let a decoder receive a
header representation with $b$ bits, including any correlated side information apart from the long-term keys
and independent auxiliary data. Suppose it supports the entire public response operation for that header on
all messages, or just the equality tests on all candidate responses with a nonempty accepting range on each
message. An unbounded decoder can in the latter case enumerate the range, obtaining the right hand side from
any accepting left hand side. Require simultaneous correctness except with probability $\xi$. These
hypotheses are stronger than preserving one final decision bit for a single submitted response.

Given the long-term keys, compare $V$ to a uniform table, in average total variation at most $b_X\delta^4$.
Indeed the non-intercept columns follow from the binary image bound of \S2. For the intercept fix the high
bits and apply the same bound to the low bits. Average over the actual uniform $A$. Other long-term data,
including the possible change to $u_o$, are generated without these columns. The signature's other
table-dependent components are charged to the code, so they need no uniformity comparison.

Subtract the response target for message zero from that for each message $2^{jc}$ with $0\le j<l_m$. This
cancels the header term and determines all $l_m$ message columns of $V$. For fixed independent data, $b$ bits
can specify at most $2^b$ possible answers to this recovery task. Randomization cannot improve the count
since the sum of decoder output probabilities is at most one per codeword. Thus
\[
 b\ \ge\ g l_m +\log_2(1-\xi-b_X\delta^4)
\]
when the logarithm is defined. In particular $gl_m=\Theta(n^2)$. More generally for arbitrary injective
coefficients $d(m)$, put $S=\{d(m)-d(0)\}$ and let $K$ be its additive span. A uniform row evaluated on $S$
gives $|K|$ equiprobable values. To see this, sum $\exp(2\pi\mathrm i\, r z/q)$ over $z\in K$. This equals
$|K|$ for rows annihilating $K$ and zero otherwise by translation. Its average over uniform $r$ is one by
geometric summation. Thus the kernel fraction is $1/|K|$ and all fibers are cosets. The operation for $n$
rows carries $n\log_2|K|\ge n^2$ bits. This explains why the sub-MB result makes no quasi-linear claim.

With full reconstruction of the field as well as the table, one instead needs
\[
                 b\ge m_\pi(g+w)+b_X g+\log_2(1-\xi-b_X\delta^4).
\]
Indeed the real field is independent uniform. For the more restricted operation that preserves one rounded
bit per field row for every independent test key, the sharp count below still applies.

\subsection{Exact sign count for the rounding operation}

For the rule $v\mapsto \lfloor(v+\Delta/2)/\Delta\rfloor\bmod 2^p$ on unsigned residues there is an exact
refinement. Put $v=y-X^T\theta$ for a residue vector $X$ and residue $y$. For $w\ge2$ let $F$ be the
sign of the most significant decoded bit, whose positive set is a cyclic interval of length $q/2$. We count
the functions of $\theta$ obtained by varying \textbf{both} $X$ and $y$. Their number is
\[
  D_{\rm bit}=2+2(2^n-1)+
           \sum_{j=2}^w \frac{2^j}{2}
                       \big((2^j)^n-(2^{j-1})^n\big).
\]
The two constant functions come from $X=0$. Call a row primitive when some entry is odd, equivalently when
its additive order is $q$. For a nonzero row of order $d=2^j$, $1\le j\le w$, the dot product ranges over the subgroup of
size $d$. Identify this subgroup with the cyclic group of order $d$. As $y$ varies the possible positive sets
there are exactly the $d$ translates of a half interval, each attained by $q/d$ choices of $y$. There are
$d^n-(d/2)^n$ rows of order $d$, by counting coordinates divisible by $q/d$ and removing rows of smaller
order.

Two rows representing the same function must be unit multiples, as proved just below. If $X'=uX$ for an odd
$u$, compare the number of changes across adjacent positions on the cycle of order $d$. A half interval
changes twice. A half interval read with stride $u$ changes $2\min(v,d-v)$ times for $v=u\bmod d$, by
counting the symmetric difference with its translate. Thus $u=\pm1\bmod d$. Negating a row merely reflects
the interval, which can be compensated by a translate. This pairs the rows for $d\ge4$. For $d=2$ the two
signs give the same row. This proves the formula.

Here let $m=m_\pi$ denote the number of rows. On the entire input space the optimal fixed length for $m$
ordered rows with zero error is exactly
\[
                       \left\lceil m\log_2 D_{\rm bit}\right\rceil .
\]
Every different tuple of functions must have a different code, since a decoder can be given any row index and
any test key. Conversely index the tuple in this finite family. This upper bound is for representing the sign
functions only. It supplies no additional operations of a signature scheme.

For the uniform field endpoint, even permitting a fraction $\xi$ of fields with an incorrectly represented
function, \textbf{exactly $m(g+w-1)$ bits} are required whenever $\xi+m2^{-n}<1/2$. Indeed $D_{\rm bit}\le
2^g q/2$ by the count. Except with probability at most $m2^{-n}$ every row has order $q$. On these inputs
each tuple of functions has exactly $2^m$ preimages including the offsets. Thus at least
$(1-\xi-m2^{-n})2^{m(g+w-1)}$ codewords are necessary, giving the same integer length. This proves sharpness
within the specified interface. For a decoder required to work on this operation, saving one bit per row is
therefore sharp at the displayed dimensions.

It remains to justify why equal sign functions force the two rows into the same unit orbit. We expand the
sign of a half interval in the basis
$\exp(2\pi\mathrm i k v/q)$ on the residue ring. This basis is orthogonal by geometric summation and has the
right cardinality. Translation by $q/2$ negates the sign, so only odd frequencies occur. On composing with
$y-X^T\theta$ the frequency set lies in the orbit of $X$ under multiplication by odd residues, which are
units. Distinct orbits are disjoint, so the corresponding functions on uniform $\theta$ are orthogonal, even
for different offsets. Equal sign functions have inner product one. The argument also permits randomized
decoders with average accuracy. Fix a codeword and row index, and let $d(\theta)\in[-1,1]$ denote the
expected predicted sign. Among functions correlated by at least $\gamma>0$ with $d$, choose one
representative per orbit. Their orthonormality gives at most $\gamma^{-2}$ representatives by subtracting the
orthogonal projection from $d$. Each orbit contains at most $q/2$ rows. For $m_\pi$ independent uniform rows,
a union over $2^b$ codewords bounds the chance of correlation at least $\gamma$ on every row by
\[
               2^b\left(\frac{q/2}{2^g\gamma^2}\right)^{m_\pi}.
\]
This is a statement about the independent-key operations. A scheme can change what the decoder needs to evaluate.

\subsection{Why one address row is possible}

Given any $J$ labels of $g$ bits, a common $b'$-bit description and $p'$ bits per address that allow recovery
of \textbf{each full label} can cover at most $2^{b'+Jp'}$ lists for a fixed deterministic decoder. To cover
all lists one needs $b'+Jp'\ge Jg$. The address mode checks only two secret scalar bits at a single address.
It neither recovers a label nor lists the possible labels in a small list. The order of the security
comparison matters. The fresh submission is fixed independently of the two projection vectors when rejection
is proved. A requirement of simultaneous rejection of every possible false label by one fixed pair of vectors
would be false.

There is a real key cost. The address mode publishes $2^{H+1}$ additional uniform blocks of $g^2$ bits each.
If an interface recovers just their applications to $\mathsf{Dig}(G)$, that already recovers the blocks.
Indeed this digit matrix is block lower triangular with unit diagonal. Before a column's sole nonzero bit all
carries stay zero, the digit at that position is $1$ or $-1$, and all other residue blocks have only zeros.
Hence the matrix is invertible modulo $q$. Such an interface needs at least $2^{H+1}g^2+\log_2(1-\xi)$ bits
by counting. Keeping this mode for $H/h$ unbounded would give superpolynomial key size. Both array modes
avoid this table. The local version spends many more field rows to reduce the number of actual probes. No
claim of minimal field length is made for it.

\section{Coherent calls}

Consider a coherent query on a register with $d$ possible addresses, an arbitrary XOR target and any
reference. Fix a signing tape and call the XOR gate $U$. Copying the address into a fresh, orthogonal record
and losing access to that record acts as
\[
 \mathcal P(\rho)=\sum_{x=0}^{d-1}\Pi_x\rho\Pi_x ,
\]
where $\Pi_x$ selects the address and leaves everything else alone. This map commutes with the controlled
$U$. It also commutes with the average over private tapes. Thus the comparison applies to randomized signing,
and to a private history that the adversary never reads.

The maximum difference of probabilities of a final binary test between the original and recorded call is
\textbf{exactly $1-1/d$}. For an upper bound, write $\mathcal P$ as the average of conjugations by $Z^j$ for
$0\le j<d$, where $Z|x\rangle=\exp(2\pi\mathrm i x/d)|x\rangle$. The geometric sum cancels all off-diagonal
address blocks. The $j=0$ term is the original state with weight $1/d$. The other test probabilities lie in
$[0,1]$, even with a reference and common further processing. For equality use a uniform positive
superposition of the addresses and a uniform positive superposition of every possible target string. XOR
fixes that target for every answer. Projection onto the initial address state succeeds with probability one
in the original channel and $1/d$ after recording.

Even per-address equality in distribution does not suffice. On two addresses compare a fair identical bit on
both with a fair bit and its complement. Each address has the same marginal in the two experiments. With
input $|+\rangle$ and XOR target $|-\rangle$, the first experiment returns $|+\rangle$ on the address
register and the second returns $|-\rangle$, up to global phase. They are perfectly distinguishable.

The two addresses can be two messages for one user. Recording the queried digest can disturb their
superposition; coupling their answers separately can miss a relative phase. In (1) we instead couple the
preparation of an entire controlled XOR map at each statistical change. The sectors in (18) bound outcome
probabilities on the original state; the simulator performs none of those projections. Disclosure exposes
only the retained classical signing key.

The read count that gives the cubic modulus concerns a path through the evaluator. It does not count
messages in a query. All message amplitudes for one user still share a tape, and each independent response
table serves at most one coherent call. Reusing the tape across calls, giving the caller a coin register
or allowing coherent corruption would require a different argument.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}